\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.1in,top=1.07in,bottom=1.08in,headheight=14pt,headsep=14pt]{geometry}
\usepackage{xcolor}
\definecolor{link}{HTML}{164D60}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,pdfencoding=auto,psdextra]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\B}{\mathcal B}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}

\newcommand{\eps}{\varepsilon}
\newcommand{\DK}{\mathrm{DK}}
\newcommand{\G}{\mathcal G}
\newcommand{\ap}{\mathrm{ap}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\hypersetup{pdftitle={Beyond the Halo Conjecture: Approximate Differentiation of Denjoy\textendash{}Khinchin Integrals},pdfauthor={Fengyou Sun}}
\title[Approximate differentiation of Denjoy--Khinchin integrals]{Beyond the Halo Conjecture: Approximate\\\ Differentiation of Denjoy--Khinchin\\\ Integrals}
\author{Fengyou Sun}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
We study signed Denjoy--Khinchin averages with the exceptional
proportion of placements taken separately for each shape.
On the line, almost-everywhere recovery for all primitives is
equivalent to bounded component counts after cancellation.
At a prescribed point of approximate differentiation the
occupied fractions of the hulls must also be bounded below.
We extend these criteria to signed box integrals and obtain
tests for weights with finite mixed derivative measures.
Coordinate cuts characterize the rectangular partitions that
preserve both box criteria. For product grids we give a sharp
comparison in terms of neighboring lengths. We then ask which
weights are projections of sets with controlled mixed variation
and uniform recovery at ordinary derivatives. Finite linear
programs converge to the optimal cost at each variation budget.
One extra coordinate attains every finite optimum. A nine-cell
weight of variation four requires a minimum variation of five
in any indicator lift.
\end{abstract}
\maketitle\enlargethispage{4pt}

\section{Signed averages and the main results}
The wide Denjoy integral recovers the increments of a primitive
from its approximate derivative. On a finite union of disjoint
intervals the integral is a sum of increments, and a single
endpoint can change that sum substantially. How many
endpoints can one allow if the exceptional set is measured in the
parameters of the averaging sets?

Section~\ref{box31:sec} extends the question to signed box
integrals in higher dimensions. Distinct faces may cancel, and a
change of section can be invisible to its volume. The proof uses
one-dimensional factors in the remaining coordinates to detect it.
Section~\ref{lift32:sec} treats parallel sections and shows why
analytic inner approximation need not preserve signed recovery.
Section~\ref{outer34:sec} gives a two-sided approximation method.
The change of anchor law is essential when an outer approximation
has much larger volume than the original set.
Sections~\ref{solo35} and~\ref{mix35} treat approximation by
one rule alone and fractional weights in several signed directions.
Theorem~\ref{adapt36:main} tests the partition on coordinate
cuts. Section~\ref{opt36} optimizes the arrangement of the
added coordinate. Example~\ref{opt36:gap} shows that even
optimal arrangements can increase variation.

We work on $I=[0,1]$ with Lebesgue measure $|\cdot|$.
Primitives and test functions are real-valued, and $C(Y)$
denotes the real space of continuous functions on $Y$.
The interval can be changed by an affine map. For continuous
$F$ and $x\in I^\circ$, write $F'_{\ap}(x)=a$ if for all $\eps>0$
\begin{equation}\label{apdef}
 \big|\{0<|t|<h: |F(x+t)-F(x)-at|>\eps |t|\}\big|=o(h).
\end{equation}
We use the descriptive definition of the Denjoy--Khinchin integral,
also called the wide Denjoy integral \cite[Chapter VIII]{Saks}.
A continuous $F$ is generalized absolutely continuous, written
$ACG$, if $I$ is covered by countably many sets on each of which
$F$ is absolutely continuous in the following sense. For each
$\eps>0$ some $\delta>0$ makes
$\sum_i|F(v_i)-F(u_i)|<\eps$ for all finite systems of intervals
with disjoint interiors, endpoints in that set and total length
less than $\delta$. A finite measurable $f$ has primitive $F$
if $F$ is continuous and $ACG$ and $F'_{\ap}=f$ almost everywhere.
Its integral on $[u,v]$ is $F(v)-F(u)$. We verify uniqueness
of increments below. A finite linear combination of primitives
is a primitive of the corresponding combination of integrands.
Take common refinements of the covers and intersect the good sets
of increments in \eqref{apdef}.

Let $\G$ be any nonempty family of sets $G\subset\R$, each a
finite union of open intervals with $\inf G=0$ and $\sup G=1$. These normalize the shapes
modulo translations and positive dilations. Fill in missing single
points between adjacent components only when counting intervals
and evaluating increments. Anchors still range over $G$. Thus,
up to finitely many points,
\[
 G=\bigcup_{\ell=1}^{n(G)}(a_\ell,b_\ell),\qquad
 a_1=0,\quad b_{n(G)}=1,\quad b_\ell<a_{\ell+1}
 \quad(1\le\ell<n(G)).
\]
Touching intervals contribute opposite increments at their common
endpoint. Write $D(G)$ for the remaining $m(G)=2n(G)$ endpoints
and put $\sigma_e=1$ at right endpoints and $\sigma_e=-1$ at left
endpoints. Then
\begin{equation}\label{avg}
 A_{G,z,r}F(x)=\frac{1}{r|G|}
    \sum_{e\in D(G)}\sigma_e F(x+r(e-z))
 =\frac{1}{r|G|}\int_{x+r(G-z)}^{\DK}f .
\end{equation}
Here $z\in G$, $r>0$, and we require the closed hull of
$R=x+r(G-z)$ to lie in $I$. The last integral means the integral
of $f\ind_R$ on $I$. To obtain its primitive, sum
$F(\min(v,\max(u,t)))-F(u)$ over the components $(u,v)$ of $R$.
Each summand, as a function of $t$, is continuous and $ACG$ by
restriction and constant extension. The sum is $ACG$ by taking
common refinements of the finitely many covers, and has approximate
derivative $f\ind_R$ almost everywhere. The endpoint sum itself
makes sense for every continuous $F$.

The number $z\in G$ specifies the point sent to $x$. We call it
the anchor. For $0<h<\operatorname{dist}(x,\partial I)$ define
\begin{align}
 P_G(F;x,h,a,\eps)
 &=\frac{2}{h^2|G|}\int_0^h\!\int_G
   \ind_{\{|A_{G,z,r}F(x)-a|>\eps\}}\,dz\,r\,dr,\label{PG}\\
 Q_{G,z}(F;x,h,a,\eps)
 &=\frac1h\big|\{0<r<h:|A_{G,z,r}F(x)-a|>\eps\}\big|.\label{QG}
\end{align}
Indeed $u+rG$ contains $x$ when $u=x-rz$ for $z\in G$.
The Jacobian $r$ gives exactly the normalized area in \eqref{PG}.
No distribution on shapes is used. We take the supremum over
$G$ \emph{after} measuring each exceptional set.
For \eqref{QG} the anchor is fixed as the radius varies.
With $a$ free, the exceptional proportions are lower semicontinuous
in $(x,h,a)$ by scaling $r=ht$ and applying Fatou's lemma.
The suprema over $G$, or over $(G,z)$, are again lower
semicontinuous on this common open domain. Substituting a Borel
version of $f(x)$ therefore gives measurable functions, without
any measurability assumption on the family of shapes. For fixed $x$ the suprema remain lower
semicontinuous in $h$. Thus in testing the limits below one can
take the supremum over rational $h$ in each interval
$0<h<\min(1/k,\operatorname{dist}(x,\partial I))$, then let
$k\to\infty$. Indeed a strict inequality at a cutoff persists on
a neighborhood of that cutoff, which contains a rational one.
Here a term for an inadmissible rational $h$ is assigned value zero. It suffices to test tolerances $\eps=1/l$,
$l=1,2,\ldots$, by monotonicity.

\begin{theorem}[Almost-everywhere criterion]\label{ae}
The following conditions are equivalent.
\begin{enumerate}
\item $\sup_{G\in\G}n(G)<\infty$.
\item For every wide Denjoy primitive $F$ of $f$, at almost every
$x$ and for every $\eps>0$,
$\displaystyle\lim_{h\downarrow0}\sup_{G\in\G,\ z\in G}
 Q_{G,z}(F;x,h,f(x),\eps)=0$.
\item For every such $F$, at almost every $x$ and for every $\eps>0$,
$\displaystyle\lim_{h\downarrow0}\sup_{G\in\G}
 P_G(F;x,h,f(x),\eps)=0$.
\end{enumerate}
The exceptional null set may depend on the pair $(F,f)$.
If (1) fails, then for every $0<\eta<1$ there exist a pair
$(F,f)$ as above, a compact $K\subset I^\circ$ with $|K|>1-\eta$,
shapes $G_j\in\G$ and $h_j\downarrow0$ with $F=F'_{\ap}=f=0$
on $K$ and
\begin{equation}\label{bad}
 \inf_{x\in K}P_{G_j}(F;x,h_j,0,L)\to1,\qquad
 \inf_{\substack{x\in K\\ z\in G_j}}Q_{G_j,z}(F;x,h_j,0,L)\to1
 \quad(L>0).
\end{equation}
For any one prescribed finite nondecreasing
$\Psi\ge0$ with $\Psi(0)=0$ and $\Psi(t)=o(t)$ at infinity,
the same construction gives
\[
 f\in\bigcap_{1<q<\infty}L^{1,q}(I),\qquad
 f\notin L^1(I),\qquad \int_I\Psi(|f|)<\infty .
\]
The choices of $F,K,G_j,h_j$ work simultaneously for every
$L>0$ and every $1<q<\infty$. In particular the criterion is the same if just
one anchor per shape is designated in advance in (2).
\end{theorem}

\begin{theorem}[Criterion at a prescribed point]\label{point}
Fix $x\in I^\circ$. For every wide Denjoy primitive $F$
having a finite approximate derivative $a=F'_{\ap}(x)$,
consider the requirement
\[
 \lim_{h\downarrow0}\sup_{G\in\G}P_G(F;x,h,a,\eps)=0
 \qquad(\eps>0).
\]
This holds for all such $F$ if and only if
\begin{equation}\label{both}
 \sup_G n(G)<\infty,\qquad \inf_G |G|>0.
\end{equation}
The criterion is unchanged with $\sup_{G,z}Q_{G,z}$
in place of $\sup_G P_G$. When \eqref{both} fails, a counterexample
can be chosen absolutely continuous with ordinary derivative zero
at $x$. Theorem~\ref{full26} proves necessity with exceptional
proportions tending to one.
\end{theorem}

In Theorem~\ref{point} the target is the approximate derivative
of the primitive at the specified point, irrespective of the
value assigned to the integrand there. The counterexample can have
any prescribed ordinary slope $a$ by adding $a(v-x)$ to the
zero-slope construction. Indeed $\sum_e\sigma_e=0$ and
$\sum_e\sigma_e e=|G|$, so this addition shifts every average by $a$.

For a single interval we also prove the converse for the individual
function at the given point (Proposition~\ref{interval}). The
difference between the two theorems occurs because at almost every
point one can compare \emph{two} nearby endpoints on a common
large set, however small their separation.

A density basis differentiates every indicator almost everywhere
by ordinary averages over shrinking members. All bases on the
line considered here are uncentered, so each point of a member may use it.
The classical Halo question \cite{Guzman} uses a nonnegative
integrability condition. Section~\ref{halo} explains why replacing
the integral in that condition leaves the class unchanged. The
signed theory above has a different obstruction, visible even when
the halo grows linearly. Neither geometric criterion assumes a finite halo or the density
basis property.

\section{The interval and the nonnegative modular}\label{halo}
We recall the interval argument used throughout. For $g\in L^1(\R)$
let $M_{\rm int}g(x)$ be the supremum of the averages of $|g|$
over bounded open intervals containing $x$. For $\lambda>0$,
\begin{equation}\label{weakint30}
 |\{M_{\rm int}g>\lambda\}|\le 3\|g\|_1/\lambda.
\end{equation}
From any finite list of witnessing intervals select disjoint
ones greedily by decreasing length. Each discarded interval meets
a selected one of at least its length and lies in its concentric
triple. The selected lengths sum to at most $\|g\|_1/\lambda$.
Exhaust the open level set by finite unions of witnesses.

For $g\in L^1(I)$ extend $g$ by zero to the line and put
\[
 \omega_g(x,h)=\sup_{0<t\le h,\ \sigma=\pm1}
 \frac1t\int_0^t |g(x+\sigma s)-g(x)|\,ds .
\]
For fixed $x$, the inner average is continuous for $t>0$,
so rational $t$ suffice for measurability. For continuous
compactly supported $b$ the upper limit of
$\omega_g(x,h)$ as $h\downarrow0$ is at most
$M_{\rm int}(g-b)(x)+|g(x)-b(x)|$, by enlarging one-sided
intervals slightly. By \eqref{weakint30} and Markov's inequality
the measure where that upper limit exceeds $\eps$ is at most
$8\|g-b\|_1/\eps$. Continuous compactly supported functions
approximate $g$ in $L^1$ by regularity and simple approximation.
Thus $\omega_g(x,h)\to0$ a.e. These are the Lebesgue points
used below. In particular almost every point of a measurable
subset of $I$ is a density point, by taking its indicator.
The primitive $v\mapsto\int_0^v g$ is absolutely continuous by
absolute continuity of the integral and has ordinary derivative
$g(x)$ at each interior Lebesgue point.

\begin{lemma}\label{positive}
If $F$ is a wide Denjoy primitive and $F'_{\ap}\ge0$ almost
everywhere, then $F$ is nondecreasing and absolutely continuous.
In particular, for a nonnegative integrand on $I$, wide Denjoy
integrability and Lebesgue integrability are equivalent and give
the same value.
\end{lemma}
\begin{proof}
First an $ACG$ function maps null sets to null sets. On one piece
of its cover, cover the portion of a null set by an open set of
length below the absolute continuity threshold. In each component
choose two points of this portion whose values approximate the
extreme values there, ignoring empty components. Summing over
finitely many components and then taking suprema bounds the sum
of the image diameters by the prescribed tolerance. This bounds
the outer measure of the image of the portion in this piece.
Countably many pieces suffice.

For $c>0$ put $H(t)=F(t)+ct$. It is $ACG$ on the same cover,
so it has the same null-set property
and strictly positive approximate derivative off a null set $Z$.
If $H(u)>H(v)$ for $u<v$, choose an intermediate value outside
$H(Z)$. At its first attainment after $u$, all sufficiently near
left difference quotients are nonpositive. This contradicts
\eqref{apdef}. Let $c\downarrow0$. This proves monotonicity.
In particular two primitives of the same integrand differ by a
constant, since their difference is $ACG$ on the common refinement
of the covers and both signs have zero approximate derivative a.e.

To prove integrability write $f=F'_{\ap}$ a.e. For $0<h<1$ set
\[
 D_h(x)=\frac1h\int_0^h
      \ind_{\{x+t\le1\}}\frac{F(x+t)-F(x)}{t}\,dt,
\]
extending $F$ constantly beyond $1$. The integrand is nonnegative.
At each interior point with approximate derivative $f(x)$,
the quotients are at least $f(x)-\eps$ except on $o(h)$ of the
positive increments. Hence $\liminf_{h\downarrow0} D_h(x)\ge f(x)$.
For $0<t<1$,
\[
 \int_0^{1-t}\frac{F(x+t)-F(x)}{t}\,dx
 =\frac1t\left(\int_{1-t}^1 F-\int_0^t F\right)
 \le F(1)-F(0).
\]
Tonelli and Fatou along $h=2^{-j}$ give $\int_I f\le F(1)-F(0)$.
The preceding interval argument shows that the indefinite
Lebesgue integral of $f$ is a wide Denjoy primitive. By uniqueness
it equals $F-F(0)$, giving absolute continuity and equality of
the two integrals on every subinterval. This also proves the
converse for nonnegative Lebesgue integrable functions.
\end{proof}

For the family $\B$ of all translates and positive dilates of
the shapes, define
\[
 M_\B g(x)=\sup_{x\in R\in\B}\frac1{|R|}\int_R |g|,\qquad
 \Phi(t)=\sup_{0<|E|<\infty}
 \frac{|\{M_\B\ind_E>1/t\}|}{|E|}\quad (t>1).
\]
Here the halo is tested on $\R$. Use $\Phi(t)=t$ for $0\le t\le1$
and suppose the halo is finite. Testing on subsets of one member
with relative measure tending to $1/t$ from above gives $\Phi(t)\ge t$.
The function $\Phi$ is nondecreasing, hence measurable.
Indicator tests are unchanged by the choice of integral.
Lemma~\ref{positive} applied to $\Phi(|f|)$ shows that finiteness
of its wide integral is equivalent to its Lebesgue integrability.
Then $f\in L^1(I)$ and all individual averages agree as well.

For such inputs even the condition on the number of components
disappears. At any interior Lebesgue point of $f$, take the
indefinite Lebesgue integral $F$. Substitution and
Tonelli's theorem give, for $0<h<\operatorname{dist}(x,\partial I)$,
\[
 \frac1h\int_0^h|A_{G,z,r}F(x)-f(x)|\,dr
 \le\frac1{|G|}\int_G\frac1h\int_0^h
       |f(x+r(y-z))-f(x)|\,dr\,dy\le\omega_f(x,h).
\]
Indeed the inner average is zero at $y=z$ and otherwise uses
one side of $x$ up to distance $h|y-z|\le h$. One may use a
Borel version agreeing with $f$ at $x$, since the averages on
every positive-length copy are unchanged. Markov's inequality
and $2r/h^2\le 2/h$ give
\begin{equation}\label{lebest}
 \sup_{G,z}Q_{G,z}(F;x,h,f(x),\eps)
 \le \omega_f(x,h)/\eps,\qquad
 \sup_G P_G(F;x,h,f(x),\eps)\le 2\omega_f(x,h)/\eps .
\end{equation}
The right sides tend to zero. With the usual Lebesgue average
the argument works for arbitrary measurable shapes of positive
length and diameter one.

\begin{proposition}\label{interval}
For $G=(0,1)$ and any continuous $F$ the convergence
$P_G(F;x,h,a,\eps)\to0$ for every $\eps>0$ is equivalent to
$F'_{\ap}(x)=a$.
\end{proposition}
\begin{proof}
Put $g(t)=F(x+t)-F(x)-at$. The substitution $u=rz$, $v=r(1-z)$
turns the law into uniform area on $u,v>0$, $u+v<h$. The error is
$|g(v)-g(-u)|/(u+v)$. Under \eqref{apdef}, the two bad endpoint
strips have area $o(h^2)$, since each has width in measure
$o(h)$ and sections of length at most $h$. Off their union
the numerator is at most $\eps(u+v)$.

Conversely put $h=2s$. For fixed $\eps>0$ the exceptional set
where $|g(v)-g(-u)|>2\eps s$ in $(0,s)^2$ has area $o(s^2)$.
Choose $u_s$ with exceptional section of length $o(s)$ and write
$c_s=g(-u_s)$. Apart from $o(s)$ values of $u$, more than half
the $v$ are good for $u$, so one of them is also good for $u_s$.
Thus $|g(t)-c_s|\le4\eps s$ off a set of length $o(s)$ in
$(-s,s)$. Comparing the overlapping good sets at $s$ and $s/2$
gives $|c_s-c_{s/2}|\le6\eps s$ for all small $s$. By continuity
$c_{2^{-k}s}\to0$, whence $|c_s|\le12\eps s$. For $|t|\ge\gamma s$
the error quotient is at most $16\eps/\gamma$ outside the
exceptional set within $(-s,s)$. Given $\tau>0$ and $0<\gamma<1$,
take $\eps=\tau\gamma/16$. The limsup of the exceptional length
for tolerance $\tau$, divided by $s$, is at most $2\gamma$.
Let $\gamma\downarrow0$.
\end{proof}

\section{Comparing endpoints on a common set}\label{good}
\begin{lemma}\label{secant}
Suppose $F$ is continuous and $F'_{\ap}=f$ almost everywhere,
with $f$ finite and measurable. Up to a null set, $I^\circ$ is
covered by countably many compact sets $K$ such that for every
$x\in K$,
\[
 \sup_{\substack{u,v\in K\cap[x-h,x+h]\\u<v}}
 \left|\frac{F(v)-F(u)}{v-u}-f(x)\right|\longrightarrow0
 \quad(h\downarrow0),
\]
with empty supremum interpreted as zero. The compact sets may be
chosen so that $f$ is continuous on each of them and
$F'_{\ap}(x)=f(x)$ at every point of each set.
\end{lemma}
\begin{proof}
For $j\ge1$ let $B_j(y,s)$ be the length on the left of
\eqref{apdef} with $(x,h,a,\eps)=(y,s,f(y),1/j)$, divided by $s$.
Count only increments with $y+t\in I$. These quantities are
measurable in $y$ by integration. Fix $0<\eta<1$. To obtain a large
compact set of continuity for $f$, truncate $f$ at height $T$
so that $|\{|f|>T\}|<\eta/8$. On $\{|f|\le T\}\cap I^\circ$
approximate it uniformly by a sequence of finite-valued measurable
functions. For the $j$th one choose compact subsets of its level
sets losing total measure less than $\eta 2^{-j-3}$. On their
finite union the approximant is continuous. Intersect these unions
over $j\ge1$. On that compact set of measure $>1-\eta/2$, $f$
is continuous by uniform convergence.

For each $j,l\ge1$, $B_j(y,2^{-k})\to0$ a.e. as $k\to\infty$.
Thus for some $k_{jl}$ the set where
$\sup_{k\ge k_{jl}}B_j(y,2^{-k})>1/l$ has measure less than
$\eta 2^{-j-l-2}$. Remove all these sets and take a compact subset
$K$ of measure $>1-\eta$ by inner regularity. For each fixed $j$
the dyadic convergence is now uniform on $K$.
For $2^{-k-1}<s\le2^{-k}$ we have
$B_j(y,s)\le2B_j(y,2^{-k})$. Taking $\eta\downarrow0$ along a
sequence gives the desired countable cover up to a null set.
The uniform estimates at all tolerances also give \eqref{apdef}
at every point of $K$.

For $u<v$ as above use radius $v-u\le2h$ at both endpoints.
The uniform estimate at this radius is important since $v-u$
can be arbitrarily small compared with $h$.
For fixed $j$ and all sufficiently small $h$, each endpoint
excludes less than a quarter of $(u,v)$. At a point $w$ good for
both, the triangle inequality gives
\[
 \left|\frac{F(v)-F(u)}{v-u}
     -\frac{w-u}{v-u}f(u)-\frac{v-w}{v-u}f(v)\right|\le 1/j.
\]
The error relative to $f(x)$ is bounded by $1/j$ plus the
modulus of continuity of $f|_K$ at distance $h$. Let $h$ tend
to zero, then $j$ to infinity. The estimate is uniform on $K$.
\end{proof}

\begin{proof}[Sufficiency in Theorem~\ref{ae}]
By the density theorem almost every $x$ belongs to one of these
compact sets $K$ and is a density point of that same set. Put
\[
 \Omega_x(h)=\sup_{0<t\le h}\frac{|[x-t,x+t]\setminus K|}{t}.
\]
This tends to zero. For $0<|v|\le1$ and any measurable set
$B\subset I$ we have
\begin{equation}\label{rays}
 \frac{|\{0<r<h:x+rv\in B\}|}{h}
 \le\frac{|B\cap[x-h|v|,x+h|v|]|}{h|v|}.
\end{equation}
With $B=I\setminus K$ the right side is at most $\Omega_x(h)$.
For this choice of $B$, the left side is zero also when $v=0$. Apply this to $v=e-z$ for
each reduced endpoint. Except on a fraction at most
$2n(G)\Omega_x(h)$ of radii, all endpoints lie in $K$. The
average then combines the secants of Lemma~\ref{secant} with
nonnegative weights $(b_\ell-a_\ell)/|G|$ summing to one. Thus for
fixed $\eps>0$ and all sufficiently small $h$,
$\sup_{G,z} Q_{G,z}\le2(\sup_G n(G))\Omega_x(h)$.
This proves (1) implies (2). Since $2r/h^2\le2/h$, we have
$P_G\le2\sup_{z\in G} Q_{G,z}$ and (2) implies (3).
\end{proof}

\begin{proof}[Sufficiency in Theorem~\ref{point}]
Put $N=\sup_G n(G)$, $\alpha=\inf_G|G|$ and
$\tau=\alpha\eps/(2N)$. Let $B$ be the set of $u\in I$ where
$|F(u)-F(x)-a(u-x)|>\tau|u-x|$. By \eqref{apdef},
$\sup_{0<s\le h}|B\cap[x-s,x+s]|/s\to0$. By \eqref{rays} and
a union bound over at most $2N$ endpoints, all endpoint errors
are at most $\tau r$ outside a fraction of radii tending to zero
uniformly in $G,z$. A zero displacement always has zero error.
Since $\sum_e\sigma_e=0$ and $\sum_e\sigma_e e=|G|$, the affine
part contributes exactly $a$ and the remaining error is at most
$2N\tau/\alpha=\eps$. This proves both limits.
\end{proof}

\section{Many endpoints and failure on a large set}\label{failure}

We now prove necessity in Theorem~\ref{ae}. A tall perturbation
of $F$ supported on a very short interval changes a signed average
only if an endpoint enters that interval. With sufficiently many
endpoints we can arrange that this happens for almost all
placements. Varying the height at one of the endpoints controls
cancellation from all the others.

\subsection{Selection on one scale}
For a fixed shape $G$ write $m=m(G)$ and
$\Delta=\min_{e\ne e'}|e-e'|$ over its reduced endpoints.
For a continuous $V$ write
\[
 S_V(x,z,r)=\sum_{e\in D(G)}\sigma_e V(x+r(e-z)).
\]
Fix $0<\epsilon<1/8$, $0<h<1/8$ and a positive integer $j$.
Let $D$ be a finite union of closed intervals in $I$, possibly
empty, and put
\[
 X=\{x\in(2h,1-2h):\operatorname{dist}(x,D)>2h\},\qquad
 H=10(j+1)h/\epsilon .
\]

\smallskip\noindent\emph{A concentration bound.}
If a bounded function $Y$ of finitely many independent variables changes by
at most $c_i$ upon changing variable $i$ alone, then
\begin{equation}\label{conc27}
 \Prb(Y>\E Y+t)\le \exp(-2t^2/\textstyle\sum_i c_i^2)
 \qquad(t>0).
\end{equation}
Indeed, reveal the variables in order and subtract successive
conditional expectations. Given the past, the next difference
has mean zero and lies in an interval of length $c_i$, by averaging
over the remaining variables. Its conditional log moment generating
function has value and slope zero at zero and second derivative
at most $c_i^2/4$, since this derivative is the variance under
exponential weighting and one can center at the interval midpoint.
Twice integrating in $s\ge0$ bounds each conditional log moment
generating function by $s^2 c_i^2/8$. Iteration using conditional
expectation gives
$\E\exp(s(Y-\E Y))\le\exp(s^2\sum_i c_i^2/8)$.
Exponential Markov at $s=4t/\sum_i c_i^2$ proves \eqref{conc27},
with the constant case immediate.

\begin{lemma}\label{choose}
Suppose $e^{-m\epsilon/2}\le\epsilon$. For every sufficiently
fine equal partition of $I$ of mesh $\ell$ there is a union $B$
of closed cells missing $D$, with $|B|\le2\epsilon$, and a
continuous $V$ supported on $B$, with $0\le V\le H$, such that
for every $x\in X$ satisfying $M_{\rm int}\ind_B(x)\le\sqrt\epsilon$,
\begin{equation}\label{sel}
 \sup_{z\in G}\frac1h
 |\{0<r<h:|S_V(x,z,r)|\le(j+1)h\}|
 \le 6\epsilon+\sqrt\epsilon .
\end{equation}
Here $M_{\rm int}$ is the uncentered interval maximal operator of
\eqref{weakint30}.
On each chosen cell $V$ has height in $[H/2,H]$ except on two
outer strips of width at most $\epsilon h\Delta\ell/(4m)$, where it may
use arbitrary continuous monotone transitions to zero.
\end{lemma}
\begin{proof}
Call a cell eligible if its closure misses $D$. Independently mark
each eligible cell with probability $\epsilon$ and give it an
independent height uniform on $[H/2,H]$ if marked and zero
otherwise. Use these constant values on half-open cells, obtaining
a step function $W$ with zero values on ineligible cells.
Let $B$ be the union of closures of marked cells.
We have $\E|B|\le\epsilon$. The mark and the height are sampled
once per cell for the entire parameter set.

For $z\in G$ omit a nearest endpoint $e_0$ to $z$, choosing the
smaller in a tie. Every other $e$ has $|e-z|\ge\Delta/2$.
For $x\in X$ let $Y(x,z)$ be the length divided by $h$ of the
set of $\epsilon h\le r<h$ where
\[
 \left|\sum_{e\ne e_0}\sigma_e W(x+r(e-z))\right|\le(j+1)h .
\]
Take $\ell<\epsilon h\Delta/2$. For each such $r$ the images lie
in distinct eligible cells by separation and the definition of $X$.
The probability that none of the $m-1$ retained cells is marked
is at most $e^{-(m-1)\epsilon}\le\epsilon$. Otherwise condition on
the marks and all heights except that of the first marked retained
cell in endpoint order. Its independent uniform height enters
just once with coefficient $\pm1$. The conditional probability
is at most $4(j+1)h/H$. Thus $\E Y(x,z)\le2\epsilon$ by integration in $r$.

Regard the mark and the sampled height together as one variable
for each cell. Changing a cell variable affects only radii at
which a retained image visits that cell, a fraction at most $2m\ell/(h\Delta)$.
There are $1/\ell$ variables. Consequently \eqref{conc27} gives
\[
 \Prb\{Y(x,z)>3\epsilon\}\le
 \exp\big(-\epsilon^2h^2\Delta^2/(2m^2\ell)\big).
\]
For each choice of $e_0$ cover the parameter square by a grid
in $(x,z)$ of mesh $b=\epsilon h\Delta\ell/(64m)$, taking one admissible
representative from each occupied box with that choice of $e_0$.
Fix the representatives before sampling. There are $O(mb^{-2})$ representatives. Within a box images move
by at most $2b$. For one retained endpoint, crossings of a grid
boundary in $I$ are confined to radii at which its representative
image is within $2b$ of one of at most $2/\ell$ boundaries.
The total fraction for all retained endpoints is thus at most
$16mb/(h\Delta\ell)\le\epsilon$. Thus the finite net event on which all representatives
satisfy $Y\le3\epsilon$ ensures $Y(x,z)\le4\epsilon$ everywhere.
The union bound gives failure probability
$O(mb^{-2})\exp(-\epsilon^2h^2\Delta^2/(2m^2\ell))=o(1)$ as
$\ell\downarrow0$ with the other parameters fixed. By Markov, $|B|\le2\epsilon$ has probability
at least $1/2$. Choose a realization satisfying both bounds.

Use transitions of width at most $\epsilon h\Delta\ell/(4m)$
on the marked cells. For the retained
endpoints the total fraction of radii meeting any strip is at most
$(2m/(h\Delta))\,\epsilon h\Delta/(2m)=\epsilon$.
For the omitted endpoint with $e_0\ne z$, substitution bounds the
fraction of visits to $B$ by $M_{\rm int}\ind_B(x)\le\sqrt\epsilon$
using the one-sided average along its ray.
For open intervals through $x$ this comparison follows by
slightly enlarging the ray interval and taking a limit.
If the displacement is zero, $x$ is outside $B$ since every point
of this finite union of nondegenerate closed intervals has maximal
value one. Restoring also $r<\epsilon h$ proves \eqref{sel}.
\end{proof}

\subsection{The derivative of a transition}
We choose the transitions so that the integrand is close to the
Lebesgue threshold in a precise sense. For a measurable $g$ put
$d_g(\lambda)=\lambda|\{|g|>\lambda\}|$. We use the equivalent
distribution definition
\[
 g\in L^{1,q}(I)\ \Longleftrightarrow\
 \int_0^\infty d_g(\lambda)^q\,\frac{d\lambda}{\lambda}<\infty
 \qquad(1<q<\infty).
\]
Indeed if $g^*$ is the decreasing rearrangement of $|g|$,
layer integration gives
\[
 \int_0^1(tg^*(t))^q\frac{dt}{t}
 =\int_0^\infty q\lambda^{q-1}
       \int_0^{|\{|g|>\lambda\}|}t^{q-1}\,dt\,d\lambda
 =\int_0^\infty d_g(\lambda)^q\frac{d\lambda}{\lambda}.
\]

At stage $j$ there are at most $M=2/\ell$ transitions. For
height $A\in[H/2,H]$ join zero to $A$ on a strip of width
$w\le\epsilon h\Delta\ell/(4m)$ by the function
\[
 b\log(1+s/a),\qquad 0\le s\le w,\qquad
 a=\frac{w}{\exp(A/b)-1}.
\]
Use its reflection on the other side and a constant between.
On either strip the absolute derivative is $b/(s+a)$ with $s$
measured from the outer end. This is a bounded derivative on
each fixed strip since $a>0$, so each stage is absolutely
continuous. Its modulus exceeds $\lambda$ on length at
most $b/\lambda$ and its integral is $A$. For the a.e. derivative
$g_j$ of this stage this gives
\begin{equation}\label{lor}
 \|d_{g_j}\|_\infty\le Mb,\qquad
 \int_0^\infty d_{g_j}(\lambda)\frac{d\lambda}{\lambda}
 =\int_I|g_j|\le MH .
\end{equation}
Choose $b>0$ with $Mb\le[2^j(1+MH)]^{-j}$. Then choose $T$ so
that $\Psi(t)\le 2^{-j}t/(1+MH)$ for $t\ge T$. Uniformly for the
allowed $A$, the essential infimum of the nonzero slope moduli is
$b(1-e^{-A/b})/w$. Thus we can decrease $w$ so all such slopes
are at least $T$. This gives $\int_I\Psi(|g_j|)\le 2^{-j}$.
Use this narrower width within the allowance in Lemma~\ref{choose}.
The selection of the step heights is independent of the transitions. At the finitely many corners of
each stage we assign its derivative the value zero.

\subsection{Assembly of the primitive}
\begin{proof}[Necessity in Theorem~\ref{ae}]
Assume the numbers $m(G)$ are unbounded. Choose
$0<\epsilon_j<1/8$ with $\sum_j12\sqrt{\epsilon_j}<\eta/4$ and select
$G_j$ with $m_j=m(G_j)$ so large that
$\exp(-m_j\epsilon_j/2)\le\epsilon_j$. Before stage $j$ let
$D_{j-1}$ be the union of all previously chosen closed cells,
starting with $D_0=\varnothing$. Choose $h_j>0$ with
$h_j<2^{-j-3}$ and
\[
 \big|\{x\in I\setminus D_{j-1}:
        \operatorname{dist}(x,D_{j-1})\le2h_j\}\big|\le\epsilon_j .
\]
The collars decrease to the empty set as $h_j\downarrow0$,
with distance to $\varnothing$ interpreted as infinite.
Put $H_j=10(j+1)h_j/\epsilon_j$. For $j>1$ also impose
\[
 h_j<h_{j-1}/2,\qquad H_j\le h_{j-1}/(2m_{j-1}).
\]
Now take a sufficiently fine equal partition and use
Lemma~\ref{choose} and the preceding transitions to obtain
$B_j,V_j$ with $X_j$ the set $X$ for $(h_j,D_{j-1})$.
Put $D_j=D_{j-1}\cup B_j$ and
\[
 F=\sum_{j\ge1}V_j,\qquad K_0= I\setminus\bigcup_{j\ge1}
                  \operatorname{int}_I B_j .
\]
The closed supports of distinct stages are disjoint. Thus
$\|\sum_{k>j}V_k\|_\infty\le H_{j+1}\to0$ since
$H_{j+1}<h_j<H_j$. In particular $F$ is continuous. On $K_0$
the function is zero, and its restrictions to the countably many
chosen closed cells are absolutely continuous. These cells
together with $K_0$ form an $ACG$ cover. At interior density
points of $K_0$ the approximate derivative is zero, because all
increments with both ends in $K_0$ vanish. Off $K_0$, each point
has a neighborhood relative to $I$ on which $F$ equals one stage. Hence $f=\sum_j g_j$, with zero values at junctions,
is a wide Denjoy integrand with primitive $F$.

At any point at most one of the assigned $g_j$ is nonzero.
Hence the modular bounds sum, and $d_f=\sum_j d_{g_j}$.
For each fixed $1<q<\infty$, integrating
$d_{g_j}^q\le\|d_{g_j}\|_\infty^{q-1}d_{g_j}$ in \eqref{lor}
gives
\[
 \|d_{g_j}\|_{L^q(d\lambda/\lambda)}
 \le (Mb)^{1-1/q}(MH)^{1/q}\le 2^{-j}
 \quad\text{for all sufficiently large }j .
\]
Indeed, when $j(1-1/q)\ge1$ the upper bound is at most
$2^{-j}(MH)^{1/q}/(1+MH)\le2^{-j}$. Minkowski's inequality
on each finite sum followed by monotone convergence gives all
asserted Lorentz inclusions for this one function.

The set $K_0\cap D_{j-1}$ consists of finitely many cell
endpoints. Thus $|K_0\setminus X_j|\le4h_j+\epsilon_j$.
Also
$|\{M_{\rm int}\ind_{B_j}>\sqrt{\epsilon_j}\}|\le6\sqrt{\epsilon_j}$
by \eqref{weakint30} and $|B_j|\le2\epsilon_j$.
The two exceptional measures are summable. By discarding an
initial segment of the tests we can make their remaining sum
less than $\eta/4$. Since $|K_0|>1-\eta/4$, inner regularity
gives a compact set $K$ of density points in $K_0\cap I^\circ$
of measure $>1-\eta$ where $x\in X_j$ and
$M_{\rm int}\ind_{B_j}(x)\le\sqrt{\epsilon_j}$ for every remaining $j$. No such density point can belong to
a closed marked cell of positive length, even at its boundary.
Thus $F(x)=F'_{\ap}(x)=f(x)=0$ throughout $K$.

For $x\in K$ and $r<h_j$ no earlier stage contributes to $S_F$.
The tail contributes at most $m_jH_{j+1}\le h_j/2$. Outside
the exceptional radii in \eqref{sel} we have
\[
 |A_{G_j,z,r}F(x)|>
 \frac{(j+1)h_j-h_j/2}{r|G_j|}>j .
\]
This proves the radial assertion of \eqref{bad} uniformly over
$x\in K$ and $z\in G_j$. The complementary area fraction is
at most twice the supremal complementary radial fraction by
$2r/h_j^2\le2/h_j$, proving the other assertion.
In particular $f\notin L^1(I)$,
since otherwise uniqueness of the primitive and \eqref{lebest}
at Lebesgue points in $K$ would contradict \eqref{bad}.
\end{proof}

\begin{corollary}\label{linear}
For each $0<\theta<1$ there is a homothecy-invariant density
basis with $\Phi(t)\asymp_\theta t$ and $|G|\ge\theta$ for all
normalized shapes, for which \eqref{bad} holds.
\end{corollary}
\begin{proof}
For every $n\ge2$ remove $n-1$ disjoint closed gaps of equal
length and total length $(1-\theta)/2$ from $(0,1)$, leaving
$n$ intervals of equal length. Take all their shapes and all
homothetic copies. Comparison with the interval hull bounds the
maximal operator by $\theta^{-1}$ times the interval maximal
operator. Use \eqref{weakint30} for the upper halo estimate.
Hull comparison also gives differentiation at every
Lebesgue point. The one-member lower test and Theorem~\ref{ae}
finish the proof.
\end{proof}

\section{Necessity at a prescribed point}\label{annuli}
The following theorem proves the remaining implication in
Theorem~\ref{point}. We place disjoint perturbations around the
prescribed point, choosing their heights so that distant endpoints
rarely cancel. The size of each perturbation is small compared
with its distance from the point.

\begin{theorem}[Failure on a proportion tending to one]\label{full26}
If \eqref{both} fails, fix $x\in I^\circ$, a slope $a$, and a
finite nondecreasing function $\Psi:[0,\infty)\to[0,\infty)$
with $\Psi(0)=0$. There is an absolutely continuous $F$ with
$F'(x)=a$ and $\int_I\Psi(|F'|)<\infty$ such that for some
$G_j\in\G$, $h_j\downarrow0$ and every $L>0$,
\[
 P_{G_j}(F;x,h_j,a,L)\to1,\qquad
 \sup_{z\in G_j}Q_{G_j,z}(F;x,h_j,a,L)\to1 .
\]
The radial proportions also tend to one in mean square for
normalized Lebesgue measure on $G_j$. In fact, if $\inf_G|G|=0$,
the convergence of $Q$ to one is uniform over all $z\in G_j$.
Otherwise there is a $u_*\in[0,1]$ such that it is uniform for
\[
 z\in G_j,\qquad |q_{G_j}(z)-u_*|\ge\gamma,\qquad
 q_G(z)=|G\cap(0,z)|/|G|,
\]
for each fixed $\gamma>0$. In particular a common rank $u\in(0,1)$
can be used at every stage, except for at most one limiting rank
and the countably many ranks omitted by the open shapes.
\end{theorem}
\begin{proof}
Write $m_j=m(G_j)$. If $\inf_G|G|=0$, take $|G_j|\to0$
and $k_j=1$. Otherwise failure of \eqref{both} allows us to
choose $m_j\to\infty$, and we take $k_j=m_j/2$. Then $\rho_j=|G_j|/\sqrt{k_j}\to0$.
Suppress $j$ and put $\delta=\rho^{1/8}$. Pass to stages with
$\delta<1/4$. Call an anchor good if at least $k$ endpoints
satisfy $|e-z|\ge\delta$. In the first case all anchors are
good, since an extreme endpoint is at distance at least $1/2$.
In the second put $\alpha=\inf_G |G|>0$, let $b_j$ be a median of the $m_j$ reduced
endpoints, and pass to a subsequence on which
$q_{G_j}(b_j)\to u_*$, extending $q_G$ to $[0,1]$ by the same
formula. If $|z-b_j|\ge\delta_j$, at least $m_j/2=k_j$ endpoints
are distant. Thus bad anchors have relative length at most
$2\delta_j/\alpha$ and all satisfy
$|q_{G_j}(z)-q_{G_j}(b_j)|\le\delta_j/\alpha$.

Let $\Delta$ be the minimum gap between distinct reduced endpoints
and $0<h<\operatorname{dist}(x,\partial I)/2$. Set $H=h\sqrt\rho$.
In coordinates centered at $x$ use cells
of mesh $\ell=h\tau$ contained in $\delta^2h/2\le |t|\le2h$,
with $\tau<\delta\min(\delta,\Delta)/16$ to be decreased further.
Give each such cell an independent height $H$ times a uniform
variable on $[-1,1]$. Define $V$ by the chosen height on the
middle proportion $1-\theta$ and linear transitions to zero
elsewhere on the cell, where $\theta=\delta^2/(16m)$ and
$m=m(G)$. Put $V=0$ elsewhere.

For a good anchor and $\delta h\le r<h$ all endpoint images
are separated by at least $\delta h\Delta>16\ell$.
The first $k$ distant endpoints in increasing order have images
at distances in $[\delta^2h,h]$ from $x$. Since $\ell<\delta^2h/16$,
every cell containing one of these images lies wholly in the
specified annulus. Their images meet transition strips on a fraction
of radii at most $4k\theta/\delta\le\delta$, by the total strip
length and the lower bound on their speeds. Fractions here are
relative to $h$. For each remaining radius, conditional on all
other heights, $S_V/H$ is a translate of a sum of $k$ independent
uniform variables on $[-1,1]$. Indeed the selected $k$ heights
are used on plateaux of distinct cells, no other image can use
those cells, and a sign change preserves the uniform law.

Put $u=\rho^{1/4}\sqrt k$. For $k=1$ the probability of landing
in $[-2u,2u]$ is at most $2u$. Otherwise write each variable as
half a symmetric sign plus an independent uniform variable on
$[-1/2,1/2]$. Given these latter variables the sum lies on a lattice
of spacing one with largest atom
$2^{-k}\binom k{\lfloor k/2\rfloor}\lesssim k^{-1/2}$.
For $k=2l$ this atom equals
$\prod_{i=1}^l(1-1/(2i))\le(l+1)^{-1/2}$, and adding a sign cannot
increase it. The interval contains at most $1+4u$ lattice points.
The bound $C(1+4u)/\sqrt k$ tends to zero since in this case
$k\to\infty$ and $u/\sqrt k=\rho^{1/4}$. Let $Y(z)$ be the fraction of all radii in $(0,h)$
with $|S_V|\le2Hu$. Integrating the probability bounds and adding
at most $2\delta$ for the initial radii and strips shows that
$\E Y(z)\to0$ uniformly over good anchors and all allowed meshes.

We choose one realization for all good anchors. A change of one
height affects $Y(z)$ by at most $2m\tau/\delta^2$, since an
endpoint visiting an active cell must have $|e-z|\ge\delta^2/2$.
There are at most $4/\tau$ heights. Hence by \eqref{conc27}
\[
 \Prb\{Y(z)>\E Y(z)+\delta\}
 \le\exp(-\delta^6/(8m^2\tau)).
\]
The Lipschitz bound $2H/(\theta\ell)$ for $V$ shows that changing
$z$ by at most $b=u\theta\tau/(4m)$ changes $S_V$ by at most
$Hu/2$. Use a net of $O(1+1/b)$ good anchors by selecting one
from each occupied interval of length $b$. For each fixed shape
the exponential bound beats this cardinality as $\tau\downarrow0$.
The net only tests the larger threshold $2Hu$. If the modulus at
any good anchor is at most $Hu$, it is at most $3Hu/2$ at its
representative at that same radius.
Thus the simultaneous bounds on the net apply to the smaller
threshold $Hu$ at all good anchors. No continuity of the
indicator defining $Y$ is required.
Take the grid with a boundary at $x$. In coordinates
$(v-x)/h$ its mesh is $\tau$ and its active cells are independent
of $h$. Hence after $r=hs$ the entire normalized sum $S_V/H$
depends only on $s,z$ and the normalized heights for this shape. Choose $\tau$ before $h$,
then choose heights for which the bound
$Y(z)\le\E Y(z)+\delta$ holds at all representatives. Thus
$|S_V|>Hu$ except on a fraction tending to zero uniformly over
good anchors. The exceptional radii may depend on the anchor.

At stage $j$ write $V_j$ for the chosen function and
$M_j=2H_j/(\theta_j\ell_j)$ for its Lipschitz bound, independent
of $h_j$. Take $h_j$ successively so small that
\[
 2h_{j+1}<\delta_j^2 h_j/2,\qquad
 H_{j+1}\le\min(H_j/2,h_j|G_j|/m_j),\qquad
 4h_j\big(M_j+\Psi(|a|+M_j)\big)\le2^{-j}.
\]
The first two conditions are imposed at stage $j+1$. This is
possible since $H_j/h_j$ is fixed by the shape. Every $V_j$
vanishes at $x$ and $\sum_j\|V'_j\|_1<\infty$, so
\[
 F(v)=a(v-x)+\sum_jV_j(v)
     =a(v-x)+\int_x^v\sum_j V'_j(t)\,dt
\]
is absolutely continuous. The disjoint annuli give
$\int_I\Psi(|F'|)\le\Psi(|a|)+\sum_j2^{-j}$.
On the $j$th annulus the quotient error at $x$ is at most
$2\sqrt{\rho_j}/\delta_j^2=2\rho_j^{1/4}$ and it vanishes
between the annuli. Hence the derivative is ordinary at $x$.
For $r<h_j$ all earlier stages vanish at the endpoints. Each
endpoint sees at most one later perturbation, of modulus at most
$H_{j+1}$. Thus for large $j$ on the selected event we have
\[
 |A_{G_j,z,r}F(x)-a|
 \ge \frac{H_ju_j-m_jH_{j+1}}{h_j|G_j|}
 \ge \rho_j^{-1/4}-1.
\]
This proves the claimed radial limits on good anchors.
The others have vanishing relative measure, so the normalized
mean of $(1-Q_{G_j,z})^2$ tends to zero by $0\le Q_{G_j,z}\le1$.
Explicitly, for the same arguments $x,h_j,a,L$,
\[
 1-P_{G_j}\le\frac{2}{|G_j|}\int_{G_j}(1-Q_{G_j,z})\,dz
 \le 2\left(\frac{1}{|G_j|}\int_{G_j}(1-Q_{G_j,z})^2\,dz\right)^{1/2},
\]
by $2r/h_j^2\le2/h_j$ and Cauchy--Schwarz. This proves the area limit.
For each shape only finitely many ranks in $(0,1)$ are missing, since
$q_G$ maps each component linearly onto a subinterval. The union
of the missing ranks over the chosen sequence is countable.
\end{proof}

In particular the family $(0,\delta)\cup(1-\delta,1)$,
$0<\delta<1/2$, separates the almost-everywhere and prescribed-point
criteria. Corollary~\ref{linear} exhibits failure of almost-everywhere
recovery even at an arbitrarily high fixed filling fraction.

The possible exception at one rank can be necessary when $F'(x)=a$
is an ordinary derivative. For $m\ge3$ remove $m$ disjoint closed
intervals of positive length from $(1/2,1/2+m^{-2})$ and their
reflections about $1/2$ from $(0,1)$ to obtain $G_m$.
The anchor $z=1/2$ has rank $1/2$ for every $m$, and
\[
 |G_m|\ge1-2m^{-2},\qquad
 \sum_{e\in D(G_m)}|e-1/2|\le1+4/m .
\]
By subtracting the affine part in \eqref{avg}, the absolute
error at that anchor is at most
\[
 \frac{1+4/m}{1-2m^{-2}}
 \sup_{0<|t|\le r}\frac{|F(x+t)-F(x)-at|}{|t|}.
\]
It therefore tends to zero uniformly in $m$, despite the
unbounded number of components.

\section{Signed box integrals in higher dimensions}\label{box31:sec}

\subsection{The class of integrals}
Let $d\ge2$. On $I^d$ consider finite sums
\[
 F(x)=\sum_{\nu=1}^k\prod_{i=1}^d F_{\nu i}(x_i),\qquad
 f(x)=\sum_{\nu=1}^k\prod_{i=1}^d f_{\nu i}(x_i),
\]
where each $F_{\nu i}$ is a wide Denjoy primitive of $f_{\nu i}$.
The signed integral on a box $\prod_i(a_i,b_i)$ is
$\sum_\nu\prod_i(F_{\nu i}(b_i)-F_{\nu i}(a_i))$.
Use a common rectangular grid to sum this over a finite union
of open axis-parallel boxes, ignoring the faces. Subdivision
telescopes, so the value is independent of the grid. It depends
only on $f$ up to equality almost everywhere. Indeed, if $f=0$
almost everywhere, almost every slice in the last variable vanishes
almost everywhere. For any fixed last interval, univariate uniqueness
makes the resulting sum of products in $d-1$ variables zero almost
everywhere. Induction gives zero on every box. Here Fubini is used
only for the exceptional null set.

At an interior point $x$ suppose that every
$a_{\nu i}=(F_{\nu i})'_{\ap}(x_i)$ exists finitely. The target
$A(x)=\sum_\nu\prod_i a_{\nu i}$ is intrinsic. Indeed, take
independent displacements $u_i$ uniform on $(-h,h)$. The normalized
integral on the box with opposite corners $x,x+u$ tends in
probability to $A(x)$ by \eqref{apdef} applied to its finitely
many difference quotients. For a negative displacement the
sign change of the increment cancels that of the denominator,
so this is the geometric box average. Uniqueness of limits in
probability proves independence of the representation whenever
the indicated derivatives exist.
Almost everywhere $A=f$. We first treat this finite tensor class.
Later we allow continuous dependence on transverse variables and
distinguish one coordinate of integration.

\subsection{Shapes and cancellation}
Represent a shape by $(S,G)$, where $G$ is a finite union as
above with coordinate infima $0$ and suprema $1$, and
$S=\operatorname{diag}(s_1,\ldots,s_d)$ with $s_i>0$ and
$\max_i s_i=1$. Thus $SG$ may have arbitrary eccentricity and
$V=|G|$ is the fraction of its bounding box that it occupies.
For $r=ht$ and $z\in G$ divide the signed integral on
$x+rS(G-z)$ by $r^d\det(S)V$ and denote the result by $D_{z,t,h}F(x)$,
suppressing the shape. Take $h$ less than the distance to the
boundary. In the joint law $z$ is uniform on $G$, independent of
$t$ of density $(d+1)t^d$ on $(0,1)$, by the translation
Jacobian $r^d\det S$. In the radial law fix $z$ and take $t$
uniform on $(0,1)$. Recovery means that for each tolerance the
exceptional probability tends to zero uniformly over the family
of pairs, and also over $z$ in the radial assertion. The argument
by lower semicontinuity following \eqref{QG} applies unchanged.

Extend $\ind_G$ by zero. Retain a grid level $e$ in direction $i$
if the jump in the other coordinates
\[
 J_{i,e}(y)=\ind_G(e-,y)-\ind_G(e+,y)
\]
is nonzero on a set of positive $(d-1)$-dimensional measure.
Here $e$ occupies slot $i$. Write $D_i$ for these levels and
$m_i=\#D_i$. All other cuts may be removed, since the adjoining
cells agree off their faces. For a single product, expansion gives
\begin{equation}\label{box31:corners}
 D_{z,t,h}F(x)=
 \frac{\sum_{v\in\mathcal V} c_v\prod_i
 F_i(x_i+rs_i(v_i-z_i))}{r^d\det(S)V}.
\end{equation}
Keep just the corners with nonzero integer coefficients $c_v$.
At level $e$ the coefficients are precisely the mixed endpoint
coefficients of $J_{i,e}$. Summing them over $v_\ell>y_\ell$
for every $\ell\ne i$ recovers $J_{i,e}(y)$ off the grid, by
telescoping on each interval. Extend the transverse section by zero outside its cube.
The identity for the upper sums holds there as well. If one
coordinate is negative both endpoints in that slot occur and
cancel, and above one neither occurs. Thus it also detects
coefficients on the boundary. In fact, differencing in each
transverse variable from just below to just above $v_\ell$
isolates $c_v$ for $v_i=e$, using lower sample minus upper sample.
So every coefficient at a vanishing jump is zero. Thus the projections of $\mathcal V$
are exactly $D_i$, including both $0$ and $1$, and
$\max_i m_i\le\#\mathcal V\le\prod_i m_i$.

\begin{theorem}\label{box31:main}
For any nonempty family of such pairs the following criteria hold
for either law.
\begin{enumerate}
\item Almost-everywhere recovery for all these sums is
equivalent to $\sup_{(S,G)}\max_i m_i<\infty$.
If this fails, for every $0<\eta<1$ one product with
$f\in\bigcap_{1<q<\infty}L^{1,q}(I^d)$ and a compact set of
measure $>1-\eta$ can be chosen so that along a sequence of shapes
and $h_j\downarrow0$ the joint probabilities of
$|D_{z,t,h_j}F|>L$ tend to one uniformly on the set for every
$L>0$. The target there is zero.
\item At any prescribed interior $x$, recovery for every sum with
the stated factor derivatives at $x$ is equivalent to the same
bound and $\inf_{(S,G)}V>0$. If either condition fails, the joint
probabilities above can tend to one at $x$ for a product of
absolutely continuous factors with ordinary derivatives zero at
$x_i$.
\end{enumerate}
\end{theorem}

For a product of interval unions $G_i$ the counts are $2n(G_i)$.
Connectedness alone is insufficient. In the plane join the strip
$(0,1)\times(0,1/2)$ to $m$ teeth
$(a_j,b_j)\times(1/4,1)$ with separated bases inside $(0,1)$.
The union is connected and $V\ge1/2$, while $m_1=2m+2$.

\begin{proof}[Sufficiency]
Treat one product at a time. At almost every $x$, in each
coordinate take a compact set from Lemma~\ref{secant} containing
$x_i$ as a density point. Apply \eqref{rays} to the displacements
with speeds $s_i(e-z_i)$. Outside a radial exception of size $o(1)$
uniformly in the shapes and anchors, all retained endpoints lie
in their compact sets. Each grid box then gives a product of
secants converging uniformly to the target. Their volume weights
sum to one, even if $V$ is small.

At a prescribed point subtract $F_i(x_i)$ from each factor, which
does not affect any mixed increment. Off a uniform $o(1)$ exception,
each endpoint value after subtraction equals
$rs_i(a_i(v_i-z_i)+O(\epsilon))$ by \eqref{apdef} and \eqref{rays},
for any fixed $0<\epsilon<1$. The affine terms give exactly
$\prod_i a_i$. Since $\sum|c_v|\le2^d\prod_i m_i$ by counting
grid boxes, the error is $O_{d,a}(\epsilon\prod_i m_i/V)$.
Let $\epsilon$ decrease to zero. The joint exception is at most
$d+1$ times the supremal radial one. Thus a joint counterexample
will also disprove uniform radial recovery.
\end{proof}

The proof of almost-everywhere necessity is given in
Section~\ref{lift32:sec}. It treats moving endpoints as well as
grid faces and uses no conclusion from the necessity assertion
here.

\subsection{A prescribed point}
We need a bound independent of the number of grid levels.
For a nonzero real array $a$ with $d$ indices and independent
uniform variables $U_{i,k}$ on $[-1,1]$,
\begin{equation}\label{box31:small}
 \Prb\left\{\left|\sum_{k_1,\ldots,k_d}
 a_{k_1,\ldots,k_d}\prod_i U_{i,k_i}\right|\le u\|a\|_2\right\}
 \le C_d u^{1/(4d)}\qquad(0<u<1).
\end{equation}
Here the norm is the square root of the sum of squares.
First let $Z=\sum b_k U_k$ with $\sum b_k^2=1$.
If $\max |b_k|\ge\sqrt u$, conditioning gives probability at
most $\sqrt u$ for $|Z|\le u$. Otherwise the kernel
\[
 K(y)=\int_{-1}^1(1-|s|)e^{isy}\,ds
      =\left(\frac{\sin(y/2)}{y/2}\right)^2
\]
is bounded below on $[-1,1]$ by a positive constant. Using
$|\sin w/w|\le e^{-cw^2}$ on $|w|\le1$ (by Taylor expansion
and compactness), independence gives
\[
 \Prb\{|Z|\le u\}\le C\E K(Z/\sqrt u)
 \le C\int_{-1}^1 e^{-cs^2/u}\,ds\le C'\sqrt u .
\]
For vector coefficients with $\sum\|b_k\|^2=1$, the Gram matrix
$B$ has trace one. The squared norm of $\sum b_k U_k$ has mean
$1/3$ and variance at most $C\sum B_{kl}^2$. In the centered
expansion the diagonal terms $B_{kk}(U_k^2-1/3)$ and the terms
$2B_{kl}U_k U_l$ for $k<l$ are pairwise orthogonal.
If $\|B\|_{\rm op}\le u$, this variance is at most $Cu$ and
Chebyshev gives $O(u)$ for norm at most $u$ when $u<1/4$.
Otherwise projection onto a top left singular direction of
the matrix with columns $b_k$ gives scalar coefficient norm
$>\sqrt u$ and probability $O(u^{1/4})$. Enlarge constants for
$u\ge1/4$. Contract the array successively with its independent
blocks, treating the remaining entries as a vector. Until the
first contraction whose new norm is at most $u^{1/d}$ times
its old norm, the conditional estimate applies to a nonzero array.
If no such contraction occurs the final modulus exceeds
$u\|a\|_2$. Conditioning on previous blocks, the probability of
a first loss at a specified step is at most $C(u^{1/d})^{1/4}$.
Summing over the $d$ steps gives \eqref{box31:small}.

\begin{proof}[Necessity at a prescribed point]
Put $N=\#\mathcal V$ and
\[
 W(z)^2=\sum_{v\in\mathcal V} c_v^2 \prod_i|v_i-z_i|^2 .
\]
If a condition fails we can select shapes for which $W(z)/V$
tends to infinity in probability for uniform $z\in G$. Here it
is important that each nonzero $c_v$ is an integer of modulus
at least one.

First, if $V$ is bounded below and $N\to\infty$, the expected
fraction of vertices with any coordinate distance less than
$\rho=N^{-1/(4d)}$ is at most $2d\rho/V$. With probability
tending to one at least half the vertices remain. They give
$W\ge\sqrt{N/2}\,\rho^d$.

If $V\to0$, fix $T>0$. For each $i$ choose two vertices attaining
$0,1$ in that coordinate. At least one is at distance at least
$1/2$ there. Consequently on $W\le TV$ the remaining coordinates
belong to a union $E_i$ of two sets
$\{\prod_{\ell\ne i}|v_\ell-z_\ell|\le2TV\}$ in the unit cube.
For small $V$ each $|E_i|$ is
$O_{d,T}(V(1+\log(1/V))^{d-2})$. Indeed split at each $v_\ell$
and use the volume $s\sum_{l=0}^{k-1}(\log(1/s))^l/l!$
for product at most $s\in(0,1)$ in the unit $k$-cube, obtained
by integrating the last coordinate and inducting.
The intersection of these cylinders has volume at most
$\prod_i |E_i|^{1/(d-1)}=o(V)$. To prove the corresponding inequality for nonnegative functions, integrate
$\prod_i b_i(z_{\widehat i})^{1/(d-1)}$ for general $b_i$ (here $b_i=\ind_{E_i}$),
where the hat omits slot $i$. For $d=2$ it factors. For $d>2$
integrate the last variable by H\"older on the first $d-1$
factors, replacing their $b_i$ by their last-variable integrals.
Separate $b_d^{1/(d-1)}$ by H\"older with exponents $d-1$ and
$(d-1)/(d-2)$ and apply the lower dimensional inequality to the
remaining integral. This induction works for all nonnegative
$b_i$. Dividing by $V$ proves the probability claim.

Pass to a sequence indexed by $j\ge2$ with
$W/V\ge j^{3d}$ except on probability $o(1)$.
At each stage choose $\delta=\delta_j\downarrow0$ so that except
on a further probability $o(1)$ every $z_i$ is at least $\delta$
from every retained level in its direction. There are only
finitely many levels per stage. Also restrict to $t\ge\delta$.
The numbers $u=t(e-z_i)$ on each axis satisfy $\delta^2\le|u|\le1$
and distinct levels are separated by at least $\delta\Delta$,
with $\Delta$ the minimum grid gap for this stage.

In each axis use the full cells of a mesh of width
$\gamma<\min(\delta^2,\delta\Delta)/8$ contained in
$\delta^2/2\le|u|\le2$. On each cell $C$ use a continuous
piecewise linear cutoff $\chi_C$ vanishing at its ends and
equal to one except on a total fraction $\theta$ near the ends.
The stage contribution to the $i$th primitive is
\[
 F_{i,j}(x_i+hs_i u)=hs_i j^{-1}u\chi_C(u)U_{i,C}
 \quad (u\in C),
\]
zero elsewhere, with independent uniforms on $[-1,1]$.
Conditionally on any retained anchor, the chance of hitting
a transition at any level is at most
$4(d+1)\theta\sum_i m_i/\delta$, by speed at least $\delta$.
Take this bound below $1/j$. For every remaining placement
distinct levels use distinct cells on their axis. In
\eqref{box31:corners} the stage average is therefore a multilinear
form. Each factor contributes $hs_i t/j$ times $(v_i-z_i)$
and a uniform variable. The factors $h^dt^d\det S$ cancel and
distinct vertices give different tuples of variables. Thus the
coefficient norm is $j^{-d}W(z)/V\ge j^{2d}$.
By \eqref{box31:small} its chance of modulus at most $j$ is $o(1)$.
All the discarded placements were selected before choosing the
heights. The remaining event is measurable in the finite vector
of heights and in $(z,t)$. Integrating first in the heights
bounds the expected exceptional joint probability, including all
discarded placements, by $o(1)$. Select one vector at each stage
with exceptional probability no larger than that expectation.
The normalized coordinates used here make the choice independent
of the subsequent $h_j$.

Choose $h=h_j\downarrow0$ so that in each coordinate the physical
annuli lie inside $I$ and are disjoint across stages, with the
next outer radius smaller than the previous inner radius. Also
require each stage variation in each coordinate to be at most
$2^{-j}$. This is possible since the finite normalized profile
has variation bounded independently of $h$ and of the choices of
uniforms, and the multiplier contains $h$. On the retained
placements all other stages vanish at every endpoint. The sums
$F_i=\sum_j F_{i,j}$ are absolutely continuous since the derivatives
sum in $L^1$ and each term vanishes at $x_i$. Their ordinary
derivatives at $x_i$ are zero since the stage difference quotients
are bounded by $1/j$. This proves the assertion. Adding
$a\prod_i y_i$ in the variable $y$ shifts the target and every
average by any prescribed $a$.
\end{proof}

\subsection{Primitives with continuous dependence on the remaining coordinates}
One may allow an infinite-dimensional range in any one coordinate
of a summand. For a chosen axis $i$ write $x=(t,y)$, putting $t$
in slot $i$, and let $X=C(I^{d-1})$ with the supremum norm. Take a
continuous $H:I\to X$ satisfying the $ACG$ condition in norm and
having a finite approximate derivative $g:I\to X$ in norm almost
everywhere. This means \eqref{apdef} with the norm of the
difference in $X$. We take a measurable version of $g$. To see that
one exists, extend $H$ constantly past the ends and put
$J(v)=v/(1+\|v\|)$. Average
$J((H(t+s)-H(t))/s)$ over $0<s<1/n$. For each $n$ these averages
are continuous in $t$ by bounded convergence, using first a
positive lower cutoff on $s$ and then its uniform removal.
At every point with norm approximate derivative, they converge
in norm to $J(g(t))$, by continuity at $g(t)$ and boundedness on
the exceptional increments. Apply $J^{-1}(w)=w/(1-\|w\|)$ where
the limit exists in the open unit ball and use zero elsewhere.
The Cauchy criterion and completeness make this a Borel version.
The argument applies equally to the $L^p$ ranges used below.
The associated scalar integrand $g(t)(y)$ is jointly measurable
by continuity of evaluation. Assign the box
$(a,b)\times B$ the value
\[
              \int_B [H(b)(y)-H(a)(y)]\,dy .
\]
Only the continuous difference is being integrated here.

Allow finite sums of these integrands, with different choices of $i$,
together with the tensor sums of Section~\ref{box31:sec}. Each box
value depends only on the scalar sum up to null sets. Indeed,
integrate successively by the one-variable wide Denjoy integral
in any fixed order. For a term as above, integrating any of the other
coordinates before $t$ applies a bounded linear map between spaces
of continuous functions, as does evaluation at any of the remaining
coordinates. Such maps preserve continuity, $ACG$ and approximate
differentiation in norm, directly from their defining inequalities.
Integration in $t$ then gives the difference of the transformed
primitive. After that step all remaining integrals of this term
are ordinary integrals of continuous functions. For tensor terms
the successive integrations give precisely the product of
increments. Use the pointwise versions above so
ordinary transverse sections are continuous whenever the distinguished
coordinate is fixed. This proves the box formula in every order. If the
scalar sum vanishes a.e., Fubini applied to its exceptional null set
and one-variable uniqueness show after each step that the remaining
sum vanishes a.e. The final value is zero.

\begin{corollary}\label{vector32:class}
Both exact criteria of Theorem~\ref{box31:main} hold for the
enlarged class. At a prescribed interior point require the factor
derivatives as before and the norm approximate derivative of
each $H$ at its specified coordinate. Add the values
$H'_{\ap}(x_i)(x_{\widehat i})$ to the target.
\end{corollary}
\begin{proof}
The target is intrinsic by the same independent small-displacement
test as for tensors. The $i$th quotient converges in probability
in $X$, and averaging the limiting continuous function on the
shrinking transverse box converges to its point value.

For sufficiency treat one $H$. Lemma~\ref{secant} holds with
the norm in place of the absolute value. Indeed $X$ is separable,
by interpolation on rational grids with rational values. For each
accuracy $1/j$ cover $X$ by countably many balls of that radius, keep
finitely many covering all but an arbitrarily small measure of
the inverse image, and partition their inverse images by first
membership. Take compact subsets of the pieces. On their union
the center-valued approximant is continuous. Taking summable losses
and intersecting over $j$ gives the required compact set of
continuity. The dyadic exceptional-length estimates and the
two-endpoint argument then use only the triangle inequality.

Cut the normalized shape into slabs $(a_l,b_l)\times B_l$ at
successive retained levels on axis $i$, omitting empty slabs.
Here $B_l$ is a finite box union and
$\sum_l(b_l-a_l)|B_l|=V$. At almost every observer, outside a
uniformly vanishing fraction of radii, every slab quotient of $H$
converges in norm to $g(x_i)$ by the norm secant lemma and
\eqref{rays}. Its transverse average differs from $g(x_i)(x_{\widehat i})$
by at most that norm error plus the oscillation of $g(x_i)$ within
distance $\sqrt d\,h$ of $x_{\widehat i}$. Average with weights
$(b_l-a_l)|B_l|/V$. At a prescribed point the endpoint errors
in norm are instead bounded by $\epsilon r s_i$ off a uniformly
vanishing fraction of radii. Their total normalized contribution
is at most $2\epsilon\sum_l|B_l|/V\le 2\epsilon m_i/V$.
The same oscillation tends to zero by continuity. This proves both
sufficiency assertions. Necessity follows by restriction to the tensor
subclass, with the almost-everywhere construction proved separately
in Section~\ref{lift32:sec}.
\end{proof}

The enlargement is strict even among integrands outside $L^1$.
Let $\phi_j$ be nonzero continuous functions bounded by one on the
transverse cube, supported on pairwise disjoint open strips with
a common unused open strip. For $t>0$ let
\[
 H(t)(y)=\int_{1/t}^\infty\frac{\sin u}{u}\,du
               +\sum_{j\ge1}2^{-j}t^j\phi_j(y),\qquad H(0)=0 .
\]
Integration by parts bounds the improper tail by $2t$. The series
and its differentiated series converge uniformly, so $H$ is
continuous and is $C^1$ on every $[1/n,1]$, hence $ACG$ in norm.
Its derivative has term $\sin(1/t)/t$, whose absolute integral
diverges by summing over successive half periods after substitution.
The remaining derivative is bounded. Subtracting a slice in the
unused strip from slices where $\phi_j\ne0$ gives nonzero multiples
of $t^{j-1}$ for every $j$. These slices can all be chosen off any
exceptional set of transverse measure zero. Their span is infinite
dimensional even modulo null sets, whereas almost all such slices of
a finite tensor sum lie in one finite-dimensional space.

For clarity, in $\R^d$ write $\mathcal B$ for the full family
of positive dilates and translates of all $SG$ under consideration.
Its indicator constant at $0<\alpha<1$ is
\[
 C(\alpha)=\sup_{0<|E|<\infty}
 \frac{|\bigcup\{R\in\mathcal B:|E\cap R|>\alpha|R|\}|}{|E|},
\]
where $E$ ranges over measurable subsets of $\R^d$.

\begin{corollary}[An indicator test forces filling]\label{lift32:remote}
Suppose $m_i\le M$ in every direction and the full translation
and dilation family of the box unions has a finite indicator
constant $C(\alpha)$ at some $0<\alpha<M^{-d}$. Then
$\inf_{(S,G)}V>0$. In particular for an invariant density family
with finite tests at every level, the two criteria in
Corollary~\ref{vector32:class} coincide.
\end{corollary}
\begin{proof}
We give the geometric argument from \cite[Section 5]{Structure}.
There are at most $M^d$ grid boxes, so one has volume at least
$M^{-d}$ times that of the region. By translation and a positive
diagonal change of coordinates on the whole family make that box $(0,1)^d$. The region $R$ contains this
box up to a null set. Indicator ratios are unchanged by the
common transformation, since it commutes with homotheties up to
translation and multiplies both measures by the same factor. Every $b+tR$, $b\in(-1,1)^d$, $1\le t\le2$,
therefore has average of $\ind_{(-1,3)^d}$ greater than $\alpha$.
For each $v\in R$ their union contains $[v,2v]+(-1,1)^d$,
of volume at least $c_d|v|$ by inscribing a cylinder.
Thus $|v|\le C_d C(\alpha)$, uniformly in the member.
The normalizing map is diagonal up to translation, so undoing
it compares the bounding box volume with the volume of the
chosen grid box. This proves the filling bound.
\end{proof}

\section{Lifting a signed integral by parallel sections}\label{lift32:sec}

A cylinder carries each endpoint of its base to a whole face.
What happens when the endpoints move with the transverse variable?
The product and inner approximation arguments for nonnegative
averages in \cite[Sections 6--7]{Structure} motivate this question. We give the
signed arguments here, including the obstruction for balls.

\subsection{Definition and geometric data}
Take $i=1$ in the preceding function-valued definition and write
$Y=I^{d-1}$, $P:I\to C(Y)$ for the primitive and $p$ for its
norm approximate derivative. The integrand at $(u,y)$ is $p(u)(y)$.
Keep the normalization $(S,G)$ and the placement laws of
Section~\ref{box31:sec}. We now allow bounded open $G$ whose
first-coordinate sections at almost every $w\in Y$ are, up to
null sets, finite unions of intervals
$(a_l(w),b_l(w))$ after cancellation. Assume measurable endpoints
and an integrable number of intervals. These hypotheses include
bounded open convex sets and the earlier box unions.
On non-box shapes we use just this designated direction.
All section decompositions are understood modulo null sets in
the signed variable. If two finite reduced interval unions agree
almost everywhere, their step indicators agree on every open
gap between consecutive cuts of their common grid. Their reduced
endpoints and signs are therefore the same.
We make no assertion of order independence for general tensor
inputs on curved sets. For a physical copy, integrate the sum of the first-variable
increments of $P$ over the physical transverse coordinate.
This is finite by boundedness and the integrated section count.
On finite disjoint unions the values add by cancellation, since
one may refine the intervals separately on almost every fiber. If two integrands agree
almost everywhere, continuity in $y$ gives equality for all $y$
on a common full set of $u$'s. Scalar uniqueness gives equality
of increments in $C(Y)$. For integrable inputs the rule agrees
with the Lebesgue integral by scalar uniqueness on almost every
slice and Fubini. For nonnegative inputs Lemma~\ref{positive}
on the slices and Tonelli give the same conclusion.

Define the finite signed endpoint measure $\Lambda_G$ by
\[
 \int\varphi\,d\Lambda_G
 =\int_Y\sum_l\big(\varphi(b_l(w),w)-\varphi(a_l(w),w)\big)\,dw.
\]
Take Borel versions of the endpoint maps off one common null set. Right and left graphs are disjoint after cancellation, so its
variation counts both kinds of endpoints. Write $\pi(v)=v_1$,
$D=\operatorname{supp}(\pi_\#|\Lambda_G|)$, $m=\#D$, allowing
infinity, and $\nu=\pi_\#\Lambda_G$. Pushforward here means
measuring the inverse image. In $\nu$ opposite signs at different
$w$ can cancel. In particular $|\nu|\le\pi_\#|\Lambda_G|$.
The interval identities give
\[
 \nu(I)=0,\qquad \int_I s\,d\nu(s)=V,\qquad
 |\Lambda_G|(I^d)=2\int_Y n_G(w)\,dw ,
\]
where $n_G(w)$ is the number of intervals after cancellation.
Indeed each interval contributes zero mass, its length as first
moment, and two distinct endpoints on its fiber. The normalized integral at $x=(u,y)$ is
\begin{equation}\label{lift32:formula}
 T_{z,t,h}P(x)=
 \frac1{rs_1 V}\int P(u+rs_1(v_1-z_1))
        \big(y+rS'(v'-z')\big)\,d\Lambda_G(v),\qquad r=ht,
\end{equation}
where a prime deletes coordinate one. It is continuous in the
placement and observer variables for positive scale by dominated
convergence. For box unions $D=D_1$ of Section~\ref{box31:sec}.
When $D$ is finite write $a_e=\nu(\{e\})$ and set
\[
 W_G(z)=V^{-1}\sum_{e\in D}|a_e|\,|e-z_1|.
\]
A uniform tail bound will mean
\begin{equation}\label{lift32:tight}
 \lim_{L\to\infty}\sup_{(S,G)}
       |G|^{-1}|\{z\in G: W_G(z)>L\}|=0 .
\end{equation}

\begin{theorem}[One signed direction]\label{lift32:main}
For the integral \eqref{lift32:formula} and target $p(u)(y)$
the following criteria are exact.
\begin{enumerate}
\item Almost-everywhere recovery for every $P$ under either
law is equivalent to $\sup m<\infty$.
\item At a prescribed interior point, recovery for every $P$
with a norm approximate derivative there under the joint law
is equivalent to $\sup m<\infty$ and \eqref{lift32:tight}.
For the uniform radial assertion replace
\eqref{lift32:tight} by $\sup_{(S,G),\,z\in G} W_G(z)<\infty$.
\end{enumerate}
If the counts are unbounded, for each $0<\eta<1$ one can take
$P(u)(y)=F(u)\prod_{i=2}^d g_i(y_{i-1})$ with continuous
$1/2\le g_i\le 3/2$. The integrand belongs to all $L^{1,q}$,
$1<q<\infty$. Its target vanishes on a compact set of measure $>1-\eta$
where along one sequence of shapes and $h_j\downarrow0$ the joint
probability of $|T_{z,t,h_j}P|>L$ tends uniformly to one for every
$L>0$. The integrand is outside $L^1$ and can also satisfy
the sublinear modular condition in Theorem~\ref{ae}.
For scalar profiles $P(u)(y)=F(u)$ alone, both parts hold
with $D$ replaced by $D^\nu=\operatorname{supp}|\nu|$ throughout,
including in the definitions of $m$ and $W_G$.
\end{theorem}

\begin{proof}[The positive assertions]
At a density point $u$ of a compact set in the norm secant
argument above, \eqref{rays} puts the images of all $m$ levels in that set
outside a uniform $o(1)$ fraction of times. Almost every fiber secant
is then close in norm to $p(u)$. Its transverse argument is within
$\sqrt d h$ of $y$. Continuity of $p(u)$ and volume averaging
prove part~(1) in the bounded case.

For a scalar $F$ independent of $y$ the integral depends only on
$\nu$. The marginal $q(s)=\int_Y\ind_G(s,w)\,dw$ satisfies
$q(s)=\nu((s,1])$ almost everywhere by the interval identities.
Indeed on each reduced interval the difference
$\ind_{\{b_l>s\}}-\ind_{\{a_l>s\}}$ agrees with its indicator
except at the ends, so Fubini applies by the integrated count.
If $\nu$ has finite support, $q$ is a step function, and the
normalized sum is an average of secants weighted by its slab
volumes. This proves scalar sufficiency in part~(1).
For part~(2), off the exceptional radii of \eqref{rays} for
the at most $\#D^\nu$ relevant levels, the scalar error is at most
$\epsilon W_G(z)$ by the first two interval identities above.
A zero displacement contributes no remainder. Truncate $W_G$ at
a fixed large level before choosing $\epsilon$ in the joint law,
or use its uniform bound in the radial law.

For the general prescribed-point assertion let $e_1<\cdots<e_m$
be the levels. They include $0$ and $1$. Indeed every strip adjacent
to either extreme meets $G$ in positive volume by openness and
normalization, forcing positive endpoint mass arbitrarily near
that extreme.
Since the integrated count outside $D$ is zero, almost every
fiber has no endpoints outside $D$. Its occupancy is therefore
constant up to null sets on each gap. Write $q_k$ for the a.e.\ constant area of the section in $(e_k,e_{k+1})$
and put $q_0=q_m=0$. Thus $a_{e_k}=q_{k-1}-q_k$.
Set $b_e=|\Lambda_G|(\{e\}\times Y)$. We have
\begin{equation}\label{lift32:weight}
 V^{-1}\sum_e b_e|e-z_1|\le 2m W_G(z).
\end{equation}
Indeed $b_{e_k}\le q_{k-1}+q_k$. Each product of a slab area
$q_k$ with the distance of either endpoint to $z_1$ is at most
$V W_G(z)$. For $e\in\{e_k,e_{k+1}\}$ with $e\ge z_1$,
\[
 q_k(e-z_1)=\Big(\sum_{l>k}a_{e_l}\Big)(e-z_1)
          \le\sum_{l>k}|a_{e_l}|\,|e_l-z_1|.
\]
For $e<z_1$ use $q_k=-\sum_{l\le k}a_{e_l}$ on the opposite
side. Summing over the two ends of the $m-1$ gaps proves
\eqref{lift32:weight}, even at levels where $a_e=0$.

Subtract $P(u)$ and its affine first-order term in the first
coordinate. The constant cancels on each fiber. The linear term
gives a volume average of $p(u)$ at transverse arguments tending
uniformly to $y$. For any fixed $\epsilon>0$, \eqref{rays} and
the norm derivative bound the remaining normalized error by
$2m\epsilon W_G(z)$ off a uniform $o(1)$ fraction of radii.
In the joint law first discard the tail in \eqref{lift32:tight},
then choose $\epsilon$ and finally $h$. In the radial law use
the uniform bound directly.
\end{proof}

\subsection{Detecting moving endpoints}
A signed jump can have integral zero in the transverse variables.
We use continuous transverse perturbations to distinguish its two
signs. For a polynomial affine in each of $k$ independent uniforms
on $[-1,1]$, with coefficient of their product of modulus at least
$b>0$, we use
\[
 \Prb\{|P_0|\le ub\}\le k u^{1/2^{k-1}}\qquad(0<u<1).
\]
For $k=1$ use interval length. Otherwise the coefficient of the
last variable has modulus at least $\sqrt u\, b$ except on a set
bounded by induction. On its complement conditioning costs at
most $\sqrt u$.

\begin{proof}[Necessity for unbounded counts]
Choose $0<\epsilon_j<1/8$ with $\sum_j20\sqrt{\epsilon_j}<\eta$.
We build $F$ from bumps on first-axis cells with disjoint interiors.
Each $g_i$ starts at one and is changed at stage $j$ by continuous
piecewise linear perturbations bounded by $\lambda_j>0$ with
$\sum_j\lambda_j<1/2$. At stage $j$ write $\epsilon=\epsilon_j$.
Choose $M$ with $(1-\epsilon)^M<\epsilon$, then a pair with
at least $M$ points in $D$. Write $\Lambda=\Lambda_G$.

Choose $M$ intervals on the first axis, with pairwise separated
closures, each having positive $\pi_\#|\Lambda|$ mass. Inside
each corresponding band choose a continuous test $\varphi_k$,
of modulus at most one and supported in the band, with
$|\int\varphi_k\,d\Lambda|>2c$ for a common $c>0$.
Intervals here are relatively open in $I$. Such tests follow
by taking a compact subset of one sign of positive mass and an
open neighborhood within the band carrying less than half that
mass of the opposite sign, and using a continuous cutoff.

We record a uniform discretization for this fixed shape. For
$t\ge\epsilon$ let $L_i(v_i)=x_i+hts_i(v_i-z_i)$.
Partition $I$ in direction $i$ into equal cells with mesh between
$\beta hs_i/2$ and $\beta hs_i$, using the ceiling of
$1/(\beta hs_i)$ for their number. In direction one take the
half-open cell indicators $B_{1,l}$, assigning the last endpoint
to the last cell. In all other directions take the continuous
piecewise linear nodal functions $B_{i,l}$, equal to one at their
node and zero at every other node. In each direction the functions
are nonnegative and sum to one. For sufficiently small fixed
$\beta>0$, independently of $h,x,z,t$ with the images in $I$,
there are $M$ tuples with distinct first cells for which
\begin{equation}\label{lift32:cells}
 \left|\int\prod_i B_{i,l_i}(L_i(v_i))\,d\Lambda(v)\right|
          \ge c_*>0 .
\end{equation}
Indeed the products form a partition of unity whose pulled-back
supports have diameter at most $2\sqrt d\,\beta/\epsilon$.
Replace each $\varphi_k$ by a weighted sum of these products,
sampling it at one point of each nonempty support. Uniform
continuity gives integral error less than $c$ by taking $\beta$
small, using the finite variation of $\Lambda$. At most
$(4+2/\beta)^d$ products meet the image, since each image interval
has length at most $hs_i$. One term with nonzero sampled coefficient
therefore has integral of modulus at least $c_*=c/(4+2/\beta)^d$.
Choose $\beta$ also small enough that the pulled-back first cells
have diameter less than the separation of the bands, so these
selected terms have distinct first cells. This last restriction
is vacuous for one band. Choose the first admissible system of tuples
in a fixed order by testing \eqref{lift32:cells} and distinctness.
These finite comparisons are measurable. Indeed all the pulled-back
factors are jointly Borel, so integration against the two finite
parts of $\Lambda$ gives Borel functions of the parameters. The
auxiliary sampled values do not enter the comparisons.

Choose $\lambda_j$ subject to the earlier tail restrictions below,
then take $B$ so large that
\[
 b=B\lambda_j^{d-1}c_*/4>j+2,\qquad
 d((j+2)/b)^{1/2^{d-1}}<\epsilon .
\]
Let $D_0$ be the finite union of previously marked closed cells.
Choose $h=h_j$ small and put $H=Bhs_1$. The set
\[
 X=\{x\in(2h,1-2h)^d:\operatorname{dist}(x_1,D_0)>2h\}
\]
misses less than $\epsilon$ of the volume outside
$D_0\times Y$ for all sufficiently small $h$.
Use the above grids with $\beta<1$. Mark each first-axis cell
whose closure misses $D_0$ independently with probability
$\epsilon$. On marked cells put the constant height $H(3+U)/4$
and put zero on the rest, with the same half-open convention as
for $B_{1,l}$.
For $i>1$ add to $g_i$ the linear interpolant with independent
nodal values $\lambda_j U$. All the $U$'s are independent uniforms
on $[-1,1]$, also independent of the marks.

Fix $x\in X,t\ge\epsilon,z\in G$. Each selected first cell meets the
image interval, since its integral in \eqref{lift32:cells} is
nonzero. Its closure is within $h+\beta hs_1<2h$ of $x_1$,
so it is eligible. Earlier bumps vanish at every first-coordinate
image. The probability of no mark in those
cells is below $\epsilon$. Otherwise, given the marks, take the
first tuple with a marked first cell. Condition on all variables
except its height variable and the $d-1$ specified nodal variables.
In \eqref{lift32:formula} the coefficient of their product has
modulus at least
\[
       H\lambda_j^{d-1} c_* /(4hts_1 V)\ge b .
\]
The choice of tuple depends on the placement and the marks
only. Each factor $g_i$ is affine in its one unconditioned nodal
variable, with that variable's coefficient exactly the selected
nodal function times $\lambda_j$. The selected first-axis height
variable likewise has coefficient $H/4$ on exactly one cell.
There are thus no additional terms in this top coefficient.
The probability of modulus at most $j+2$ under this conditioning
is below $\epsilon$.

Count every placement with $t<\epsilon$ as exceptional and,
for $t\ge\epsilon$, count those with modulus at most $j+2$.
The expected integral over $X$ of their joint probability is at
most $\epsilon^{d+1}+2\epsilon\le3\epsilon$, by Tonelli.
The expected marked length is at most $\epsilon$. Realize the
choices so the sum of the exceptional integral and the marked length
is at most $4\epsilon$. Replace the steps
by continuous plateaux vanishing at cell edges, using the two
transitions of \eqref{lor}. If the transition strips have total
length $w$, the integral over $X$ and the joint law with
$t\ge\epsilon$ of the absolute change is at most
\[
          C_d H\|\Lambda\| w/(\epsilon hs_1 V),
      \qquad \|\Lambda\|=|\Lambda|(I^d).
\]
Indeed, for fixed $v,z,t$ the set of $x_1$ whose image
$x_1+hts_1(v_1-z_1)$ is in the strips has length at most $w$.
The change there is at most $H$ before multiplying by the
bounded transverse factors. Integrate in $x$ first and then
against $|\Lambda|$ and the placement law. Take $w$ small
enough to make the resulting bound less than $\epsilon$. The additional exceptional integral for a change
exceeding one is then at most $\epsilon$, even for diffuse
endpoint measures. Add all marked closed cells to $D_0$.

To specify all tail choices, suppose the later first-axis bumps
have total sup norm at most $u$ and the later changes of each $g_i$
at most $v$. On $X$ for $t\ge\epsilon$, \eqref{lift32:formula} bounds
the change in the average by
\[
 C_d\|\Lambda\|(u+Hv)/(\epsilon hs_1V).
\]
Indeed all $g_i$ are bounded by $2$, the present first-axis values
are at most $H$, and the products telescope. Fix positive budgets
$u_j,v_j$ making this bound at most one. At each later stage $k$
impose $H_k\le 2^{j-k}u_j$ and
$\lambda_k\le 2^{j-k}v_j$ for every $j<k$, as well as
$H_k,\lambda_k\le2^{-k-2}$ and $h_k<h_{k-1}/2$ for $k>1$.
The bounds by $2^{-k-2}$ are imposed from the first stage. Choose $\lambda_k$, then $B_k$, then $h_k$ and finally the grids.

Writing $\ell$ for the first mesh, the first primitive is continuous by uniform convergence and
$ACG$ by the closed marked cells and their complement, on which
it vanishes. It has approximate derivative zero at density points
of that complement. On marked interiors use the ordinary derivative
off the finitely many corners per stage. Reusing $M=2/\ell$ as a transition count and
the transition parameter chosen as after \eqref{lor}, the
$L^q(d\lambda/\lambda)$ norms of the stage distribution functions
$d_{p_j}$ (here $p_j$ denotes the stage derivative)
are summable for each $q>1$. Indeed their $q$th powers are at most
$(Mb')^{q-1}MH$, with $Mb'\le[2^j(1+MH)]^{-j}$ for the transition
parameter $b'$. Disjoint interiors add the distributions, so
Minkowski's inequality gives the assertion for the first derivative.
The remaining factors $g_i$ are bounded and continuous by uniform convergence, giving the same
Lorentz conclusion on $I^d$. For the modular assertion choose
the strip widths using $t\mapsto\Psi((3/2)^{d-1}t)$ in the
construction after \eqref{lor}. This function is still sublinear
at infinity, and decreasing the widths respects the estimate
for the change of the averages.

Outside all marked cylinders, whose total volume is at most
$4\sum_j\epsilon_j$, integrate in $x$ the joint probability
of final modulus at most $j$, counting points outside $X$ as
failures. The bound is $4\epsilon_j+\epsilon_j+\epsilon_j$
from the original exception, the transitions and the loss outside
$X$, respectively. Indeed, elsewhere the initial modulus exceeds
$j+2$ and the transitions and all later stages cost at most one each. Discard the points where this probability
exceeds $\sqrt{\epsilon_j}$ at any stage and remove the null
exception in the derivative assertions. The lost volume is at most
$\sum_j(4\epsilon_j+6\sqrt{\epsilon_j})$. Inner regularity gives
the required compact set in the interior. In particular the
probability of modulus above any fixed $L>0$ is at least
$1-\sqrt{\epsilon_j}$ there whenever $j\ge L$.

The product with these $g_i$ is admissible by the bounded linear
map taking $a\in\R$ to $a\prod_{i>1}g_i$ in $C(Y)$. In the
scalar-only case apply the same argument to the signed measure
$\nu$ on the axis, choosing bands of positive $|\nu|$ measure.
Use just the first grid and $g_i=1$. In \eqref{lift32:cells} only
one indicator remains, and the coefficient bound is $Bc_*/4$.
All estimates apply with $\|\nu\|$ and the one-variable
probability bound.

In either construction the integrand cannot belong to $L^1$.
Otherwise the bounds $g_i\ge1/2$ imply $f_1=F'_{\ap}\in L^1(I)$.
By uniqueness $F$ has the ordinary Lebesgue increments of $f_1$.
At any Lebesgue point $u$ with $f_1(u)=0$ the radial mean of
$|T_{z,t,h}P(x)|$ is bounded by $(3/2)^{d-1}\omega_{f_1}(u,h)$.
Indeed integrate the absolute value first over $G$ and then
average in the radius as in \eqref{lebest}, with speed
$s_1(v_1-z_1)$ of modulus at most one. The joint mean
is at most $d+1$ times this bound. Markov's inequality contradicts
joint failure on the compact set of positive measure, almost every
point of which has such a first coordinate.
\end{proof}

\begin{proof}[Completion of the almost-everywhere part of Theorem~\ref{box31:main}]
When $\sup\max_i m_i=\infty$, permute coordinates to make $m_1$
unbounded along a sequence. Use the preceding counterexample,
taking the primitive in every transverse direction to be
$\int_0^{y_{i-1}}g_i(v)\,dv$. On each grid box the mixed
increment agrees with the parallel-section integral by multiplication.
Thus one product has all the asserted properties.
\end{proof}

\subsection{The extra condition at a point}
\begin{proof}[Necessity in part~(2) of Theorem~\ref{lift32:main}]
Unbounded counts already give a counterexample at any
point of the compact set above, contained in the interior of $I^d$. To move it to a prescribed point,
translate and shrink the unit cube around that observer. On the
smaller cube use the transported scalar $F$ multiplied by the
shrink factor, and transport each continuous $g_i$ by composition.
Extend each one-variable function constantly at both ends.
Indeed, writing $x_0$ for the old observer, $x$ for the new
one and $\lambda$ for the shrink factor, a sampled point
$x_0+rS(v-z)$ goes to $x+\lambda rS(v-z)$. In
\eqref{lift32:formula} the factor $\lambda$ in the primitive
cancels that in the radius. Constant extension preserves
continuity and $ACG$, and the target is still zero. The joint failure also rules
out uniform radial recovery.

Suppose $m\le M_0$. In the scalar variant now take $D=D^\nu$
and $m=\#D^\nu$, since only the signed projection occurs.
Failure of \eqref{lift32:tight} gives a
number $\sigma>0$ and shapes with $W_G(z)>j^3$ on anchor sets
of relative measure at least $\sigma$ along $j\to\infty$.
For radial failure take one such anchor per shape and use point
mass there, with $\sigma=1$. We construct a scalar absolutely
continuous $F$ with ordinary derivative zero at the prescribed $u$.

Choose $\delta_j\downarrow0$ so that excluding anchors with
$0<|e-z_1|<\delta_j$ for some $e\in D$ loses at most $1/j$ in
the chosen law, possible by finiteness at each stage. Also take
$t\ge\delta_j$. Put $\delta=\delta_j$. Every nonzero
$v_e=t(e-z_1)$ has $\delta^2\le|v_e|\le1$. Distinct $v_e$
are separated by at least $\delta$ times the minimum level gap.
In the normalized annulus $\delta^2/2\le|v|\le2$ take the full
cells of a uniform mesh smaller than one eighth of both bounds.
On each cell $C$ let $\chi_C$ equal one except on a total fraction
$\theta$ at its ends where it decreases linearly to zero. Set
\[
 F_j(u+hs_1v)=hs_1j^{-1}v\chi_C(v)U_C\quad(v\in C)
\]
and zero elsewhere, with independent uniforms $U_C$ on $[-1,1]$.
By speed at least $\delta$, the chance of any nonzero image
meeting a transition is at most $4(d+1)M_0\theta/\delta$.
Choose this below $1/j$. A zero image contributes zero.

On the remaining placements with $W_G>j^3$, the stage average
equals
\[
      (jV)^{-1}\sum_{v_e\ne0}a_e(e-z_1)U_{C(v_e)}.
\]
The cells are distinct and a coefficient has modulus at least
$j^2/M_0$. Conditioning on the other variables gives probability
at most $M_0/j$ of modulus at most $j$. By integration a
deterministic realization has probability at least $\sigma-o(1)$
of modulus above $j$ on the retained placements. Choose $h=h_j$
so small that the physical annuli are disjoint, inside $I$, and
each stage has variation below $2^{-j}$, as in the point
construction of Section~\ref{box31:sec}. The choices in normalized
coordinates are independent of $h$. The sum is absolutely
continuous, has derivative zero at $u$ by the bound $1/j$ on
the quotients, and all other stages vanish at the retained images.
This proves necessity.
\end{proof}

The two point conditions can differ. In the plane take
\[
 G_\epsilon=((0,\epsilon)\times(0,1))\cup
       ((1-\epsilon,1)\times(0,\epsilon)),\quad
 0<\epsilon<1/4,\qquad S=\mathrm{Id}.
\]
Here $m=4$, $V=\epsilon(1+\epsilon)$, and $W_G$ is at most
three on the first rectangle and comparable to $1/\epsilon$
on the second. The latter has anchor probability
$\epsilon/(1+\epsilon)$, giving \eqref{lift32:tight} but no
uniform radial bound. The tensor theorem tests a different class
at a point, allowing singular behavior in transverse factors.

\subsection{Convex sets and analytic inner approximation}
\begin{corollary}\label{lift32:balls}
For one fixed bounded open convex shape, almost-everywhere
recovery for every $P$ in the chosen direction holds exactly for
a product of an interval in that direction and an open convex
transverse set. On every Euclidean ball in $d\ge2$ the negative
conclusion of Theorem~\ref{lift32:main} holds even with $g_i=1$,
using just that shape.
\end{corollary}
\begin{proof}
On the open convex projection the lower and upper endpoints
are respectively convex and concave, hence continuous. Indeed
boundedness on a ball bounds the secant slopes on a concentric
half ball by extending each line to the larger ball. Each endpoint
value therefore belongs to $D$. A continuous function on a
connected set with finite image is constant. Conversely a product
has two levels. For a ball normalized to diameter one its marginal
on $(0,1)$ is $c_d[s(1-s)]^{(d-1)/2}$. This is not a finite step
function even up to null sets, so $\nu$ has infinite support.
Apply the scalar conclusion.
\end{proof}

For an explicit inner exhaustion of $(-1,1)^d$ use
\[
       U_j=\left\{v:\sum_i v_i^{2j}< (1-1/j)^{2j}\right\}
        \quad(j\ge2).
\]
The norms decrease and the radii increase to one. The boundaries
are analytic since the defining gradient is nonzero there.
Every $U_j$ has a continuous nonconstant section-area profile,
so even a fixed $U_j$ permits scalar failure. For a fixed copy,
however, the section endpoints converge almost everywhere to
those of the cube, and bounded convergence gives convergence of
the signed integrals for each fixed $P$. Thus this convergence
does not pass uniformly to shrinking placements. The cube itself
has the recovery property in every coordinate direction.

Indeed take the normalized $U_j$ themselves as the successive
shapes in the scalar counterexample, possible since every projected
signed measure has infinite support. This gives \emph{one} $F$,
one compact set and $h_j\downarrow0$ with joint failure tending
to one. At almost every point of that set the unit cube recovers
the zero target uniformly in the anchor in radial probability.
Use the same $z,t$ for its placement as for the normalized $U_j$.
The cube error probability is bounded by $d+1$ times its supremal
radial error probability. Thus the two normalized averages fail
to approach each other even in probability along this sequence.

\subsection{Transverse data in a Lebesgue space}
There is also an exact reduction for rough transverse data, including
the exponent one. Suppose each shape has finitely many first-axis
levels, with no common bound assumed. Up to null sets it is a union
of slabs $(e_k,e_{k+1})\times B_k$ with measurable $B_k\subset Y$.
Indeed one may take the fibers occupied on the entire gap up to
null sets. For $1\le p<\infty$ replace $C(Y)$ by $X=L^p(Y)$
in the definition of the norm primitive, and write $H:I\to X$
and $g:I\to X$ for the primitive and its measurable approximate
derivative. On a physical slab $(a,b)\times B$ take the value
\[
                    \int_B [H(b)-H(a)](y)\,dy .
\]
This is a bounded linear pairing of the increment, independent
of representatives. Refinements telescope. Scalar uniqueness
applied to all the pairings proves independence of the primitive
whenever the integrands agree almost everywhere. The normalized
averages vary continuously for positive scales. Indeed increments
vary in $L^1$ and translated and dilated copies of a fixed
measurable transverse set vary in measure, by continuous
approximation. For an increment $D_n\to D$ in $L^1$ and moving
sets $B_n\to B$ in measure, the pairing error is bounded by
$\|D_n-D\|_1+\int_{B_n\triangle B}|D|$, which tends to zero. We use a jointly measurable representative of
$g(u)(y)$ as the almost-everywhere target. Such a representative
is obtained by approximating the measurable $X$-valued map by
countably valued maps with summable norm errors and taking the
pointwise limit where it exists, using zero elsewhere.
Indeed with errors at most $2^{-n}$ the successive differences
have summable $L^1(Y)$ norms for each $u$, giving pointwise
convergence almost everywhere in $y$ to a version of $g(u)$.

\begin{theorem}[Transfer to rough transverse data]\label{lift32:lp}
Fix either placement law. Almost-everywhere recovery for all the
above $L^p(Y)$-valued primitives is equivalent to both of the
following conditions.
\begin{enumerate}
\item $\sup m<\infty$ in the signed direction.
\item The same almost-everywhere placement limit holds for usual
Lebesgue averages of all $f\in L^p(I^d)$ on the given family.
\end{enumerate}
In particular for $p>1$ and $\inf V>0$ only the count condition
is needed. This last conclusion also holds at $p=1$ if additionally
$\inf_{(S,G)}\min_i s_i>0$.
\end{theorem}
\begin{proof}
Continuous transverse profiles embed by a bounded linear map,
so the counterexample of Theorem~\ref{lift32:main} forces the first
condition. Every $f\in L^p(I^d)$ defines
$H(v)=\int_0^v f(s,\cdot)\,ds$ in $X$. The norm of an increment
is at most the integral of the slice norms by the triangle
inequality for simple functions and approximation in $L^p$.
Hence $H$ is absolutely continuous in norm. The one-variable
Lebesgue point proof after \eqref{weakint30} applies to
$s\mapsto f(s,\cdot)$ in $X$, using continuous approximants on
$I^d$ and the scalar maximal bound on the slice norm of the
difference. It gives ordinary norm derivative $f(s,\cdot)$
almost everywhere. Fubini gives the usual integral on each slab.
This forces the second condition.

Conversely, use the norm version of Lemma~\ref{secant} as in
Corollary~\ref{vector32:class}, now using separability of $L^p$
by rational step functions. On each of the countably many
nonempty compact sets $K$ the restriction of $H$ is Lipschitz.
Indeed close secants are bounded locally by the lemma, hence
uniformly by compactness, and long ones by boundedness.
Interpolate linearly across each complementary interval and
constantly on the two exterior pieces to obtain a Lipschitz
$H_K$. For endpoints in different gaps, split at the intervening
points of $K$ nearest those endpoints to see the same Lipschitz
bound. Let $g_K$ equal $g$ on $K$ and the interpolating slope on
each gap. This map is bounded in $X$ by continuity of $g$ on $K$
and the Lipschitz bound. It is the norm approximate derivative
almost everywhere, by agreement on $K$ at its density points.
For any measurable $B\subset Y$ apply scalar uniqueness to
the pairing of $H_K$ with $\ind_B$ and the indefinite Lebesgue
integral of the pairing of $g_K$ with $\ind_B$. Thus
\[
 \int_B[H_K(b)-H_K(a)](y)\,dy
             =\int_{(a,b)\times B} g_K(s)(y)\,ds\,dy .
\]
This argument does not require a general differentiability
theorem for Lipschitz curves with values in $L^1$.

Each $g_K$ lies in $L^p(I^d)$. Outside a common null set all
their Lebesgue averages recover the target in the chosen law.
At almost every $(u,y)$ choose $K$ containing $u$ as a density
point, where also $g_K(u)(y)=g(u)(y)$. By \eqref{rays} all
first-axis endpoints lie in $K$ outside a uniformly negligible
set of times. On those good placements the signed integral
equals the integral of $g_K$ by the displayed identity. This
proves sufficiency.

Finally, a positive filling bound compares averages of absolute
errors with the averages over the enclosing axis-parallel boxes
containing the observer. For $p>1$ the maximal operator of these
boxes is bounded by the composition of the $d$ interval maximal
operators. Each is $L^p$ bounded by \eqref{weakint30}, since
discarding $|f|\le\lambda/2$ and integrating the resulting bound
against $p\lambda^{p-1}\,d\lambda$ gives a constant times
$\int |f|^p$ by Tonelli. Fubini treats the other coordinates.
Under the extra side bound use enclosing cubes of comparable
volume. Their weak $(1,1)$ estimate follows by the disjoint
selection and triple enlargement of \eqref{weakint30}, now with
factor $3^d$. In either case the continuous approximation argument
following that estimate gives even ordinary differentiation.
\end{proof}

\subsection{Ordinary norm derivatives and uniform recovery}
Return to the $C(Y)$-valued class and the section hypotheses
of Theorem~\ref{lift32:main}, allowing infinitely many endpoint
levels. At a point of ordinary norm
differentiability, a fixed ball allows recovery for every placement.
In fact we can give an exact test for a family, even when $D$ is
infinite.

\begin{theorem}[Uniform placement criterion]\label{ordinary33}
Fix $x=(u,y)$ in the interior. For all admissible $P$ with ordinary
norm derivative $P'(u)$, the limit
\[
 \lim_{h\downarrow0}\ \sup_{(S,G),\,z\in G,\,0<t<1}
     |T_{z,t,h}P(x)-P'(u)(y)|=0
\]
holds if and only if
\[
 \sup_{(S,G),\,z\in G} A_G(z)<\infty,\qquad
 A_G(z)=\frac1V\int |v_1-z_1|\,d|\Lambda_G|(v).
\]
For scalar profiles $P(u)(y)=F(u)$ the criterion uses instead
$V^{-1}\int |s-z_1|\,d|\nu|(s)$.
\end{theorem}
\begin{proof}
Subtract the constant and linear terms as before. The linear term
recovers the target uniformly by continuity of $P'(u)$ on $Y$.
Writing
\[
 \omega(h)=\sup_{0<|a|\le h}
  \frac{\|P(u+a)-P(u)-aP'(u)\|_\infty}{|a|},
\]
the absolute contribution of the remainder is at most
$\omega(h) A_G(z)$, and $\omega(h)\to0$. For scalar profiles one
can first project the signed measure.

If the bound fails, take a sequence with $A_G(z)>4j^2$, suppressing
the stage index $j$ on the shape and anchor. The measure
$d\mu=(v_1-z_1)\,d\Lambda_G/V$ has variation of mass $A_G(z)$
and gives no variation to $v_1=z_1$. Choose $0<\delta<1$ so that
$|v_1-z_1|<\delta$ carries less than an eighth of this mass.
Take a continuous piecewise linear $\chi$ between zero and one,
equal to one on $\delta\le |w|\le1$ and zero on $|w|\le\delta/2$
and $|w|\ge2$. There is a continuous function $\psi$ on $I^d$,
affine in each variable on each box of a finite grid and bounded by one in
modulus, such that
\[
                   \int\chi(v_1-z_1)\psi(v)\,d\mu(v)> A_G(z)/2 .
\]
Indeed choose disjoint compact subsets of the two signs missing
less than an eighth of the total variation. A continuous function
bounded by one taking the respective signs there is obtained from
distances to the two sets, or a constant if one is empty. Interpolate
its nodal values on a sufficiently fine grid to uniform error less
than $1/8$. The losses in the integral are at most $1/8$ from the cutoff,
$2/8$ from the omitted sign sets and $1/8$ from interpolation,
in units of the total mass, with strict inequalities.

For $r=r_j>0$ let $L_r(s,b)$ be the point
$z+r^{-1}S^{-1}((s,b)-x)$ clipped coordinatewise to $I^d$.
Use the perturbation
\[
 P_j(s)(b)=\frac{s-u}{j}\,
     \chi\left(\frac{s-u}{rs_1}\right)\psi\big(L_r(s,b)\big).
\]
At $h=2r$, $t=1/2$, clipping leaves every sampled point unchanged
in normalized coordinates. Thus its contribution is
$j^{-1}\int\chi(v_1-z_1)\psi(v)\,d\mu(v)>2j$.
In norm the curve is continuous and piecewise polynomial in $s$
on finitely many intervals, since all first-coordinate cuts are
independent of $b$. Its variation is at most $C_jrs_1$ with $C_j$
independent of $r$, by changing variable to $w=(s-u)/(rs_1)$
and using the uniform first-coordinate Lipschitz bound of $\psi$.

Choose $r_j\downarrow0$ with $2r_j<\operatorname{dist}(x,\partial I^d)$
so that for the annuli $\delta rs_1/2\le |s-u|\le2rs_1$
each successive outer radius is smaller than the preceding inner
radius and the stage variations are at most $2^{-j}$.
For each $k>j$ impose also
\[
 \|P_k\|_\infty\le
  2^{j-k}\frac{r_j s_{1,j}V_j}{1+|\Lambda_{G_j}|(I^d)} .
\]
These finitely many earlier constraints at each step are possible
since $\|P_k\|_\infty\le2r_k/k$. The sum is absolutely continuous
in norm by summable variations and absolute continuity of finite
sums. It is piecewise polynomial locally off $u$, and at $u$ its
ordinary derivative is zero by the quotient bounds $1/j$. Indeed only one annulus
can contribute at any given $s$, and its index tends to infinity
on approach to $u$.
Earlier annuli miss every sampled point at stage $j$, and the
later terms contribute at most one in total by
\eqref{lift32:formula}. Thus the averages are unbounded.
For the scalar assertion use $d\mu=(s-z_1)\,d\nu(s)/V$, take
$\psi$ on $I$ alone and keep just the first component of $L_r$.
The same proof applies with $|\nu|(I)$ in the tail constraint.
\end{proof}

\smallskip\noindent\emph{Equivalent variation test.}
Let $\beta_G=\pi_\#|\Lambda_G|$ in the general case and
$\beta_G=|\nu|$ for scalar profiles, with $A_G$ interpreted
accordingly. In the coordinates of the normalized bounding box,
\[
 \sup_{z\in G} A_G(z)
  =\frac1V\max\left\{\int_I s\,d\beta_G(s),
                       \int_I(1-s)\,d\beta_G(s)\right\}.
\]
Indeed $a\mapsto\int_I|s-a|\,d\beta_G(s)$ is continuous and
convex on $I$. Its maximum is at an end, and the first coordinate
of anchors in $G$ approaches both ends. The two entries sum to
$\beta_G(I)$. Hence the supremum lies between $\beta_G(I)/(2V)$
and $\beta_G(I)/V$. In particular, uniform recovery in
Theorem~\ref{ordinary33} is equivalent to
$\sup_{(S,G)}\beta_G(I)/V<\infty$. Every fixed shape passes this
test under the integrated section count assumption.
Consequently the failure for balls in Corollary~\ref{lift32:balls}
requires points where the approximate derivative is not an
ordinary derivative in norm.

\section{Inner exhaustion and outer approximation}\label{outer34:sec}

Cut a section into cells. An inner exhaustion keeps the full
cells. An outer approximation also keeps each cell meeting the
section in positive length. The discarded and added volumes
tend to zero. This gives no ordering of signed integrals. We prove
an error estimate, then determine when the two procedures preserve
the recovery properties of Section~\ref{lift32:sec}. A third choice,
using the occupied fraction of each cell, preserves cancellations
that either set approximation can destroy.

\subsection{Three approximations in one coordinate}
Keep the signed direction, normalized coordinates and time laws of
Section~\ref{lift32:sec}. Put $\delta=2^{-j}$, $j\ge0$, and
$C_k=((k-1)\delta,k\delta)$, $1\le k\le 2^j$. On $C_k\times Y$
put
\[
 m_k(w)=\delta^{-1}\int_{C_k}\ind_G(s,w)\,ds,\qquad
 b_j^-=\ind_{\{m_k=1\}},\quad b_j^0=m_k,\quad
 b_j^+=\ind_{\{m_k>0\}} .
\]
Write $G_j^\pm$ for the sets with indicators $b_j^\pm$.
Inclusions and limits are modulo volume zero. These measurable
slabs need not be open. No convention for a single dyadic face
affects an increment. We have
\[
 b_j^-\le b_{j+1}^-\le\ind_G\le b_{j+1}^+\le b_j^+,
 \qquad b_j^-\le b_j^0\le b_j^+.
\]
Only the two outside sequences are asserted to be monotone.

For a nonnegative slab weight $b$ with values $b_k(w)$ put
$V_b=\int b$ and
\[
 \Lambda_b=\sum_k(\delta_{k\delta}-\delta_{(k-1)\delta})
                     \otimes (b_k(w)\,dw),\qquad
 \nu_b=\pi_\#\Lambda_b .
\]
Here $\delta_a$ is unit mass at $a$. For the original set use
$V_G=V$ and the previous endpoint measures. With $\ell=rs_1$
and $\varphi(v)=P(u+\ell(v_1-z_1))(y+rS'(v'-z'))$, put
\[
 J_b=\ell^{-1}\int\varphi\,d\Lambda_b,\qquad T_b=J_b/V_b
                        \quad(V_b>0).
\]
Thus $J_b$ uses the volume of the original physical bounding box
as denominator. Keep the same $S$ even if the inner set no longer
spans that box. The formulas make sense for every $z\in I^d$.
Use the approximation's \emph{own} anchor law $b(z)\,dz/V_b$
in the joint test and all anchors in its support in the radial
test. The latter convention agrees with the original supremum for
open $G$, since the exceptional probability for a strict test is
lower semicontinuous by continuity and Fatou's lemma. Omit tests
of zero volume.

\begin{theorem}[Two-sided approximation of an increment]\label{outer34:approx}
Let $B_G=|\Lambda_G|(I^d)$ and
$\omega_P(a)=\sup_{|s-t|\le a}\|P(s)-P(t)\|_\infty$ for
$s,t\in I$. Then
\[
 |G_j^+\setminus G_j^-|\le\delta B_G,\qquad
 \max_{b\in\{b_j^-,b_j^0,b_j^+\}}|J_b-J_G|
           \le\frac{2B_G}{\ell}\,\omega_P(\ell\delta).
\]
In particular $G_j^-\uparrow G$, $G_j^+\downarrow G$ and
$T_b\to T_G$ for each fixed placement as $j\to\infty$.
In all three cases $\Lambda_b$ tends weakly to $\Lambda_G$ on
the compact box and
\[
 |\Lambda_b|(I^d)\le B_G,\qquad
 |\Lambda_b|(I^d)\longrightarrow B_G .
\]
For $b_j^0$ the total variations increase to their limits, both
for the full measures and for the projected signed measures $\nu_b$.
\end{theorem}

\begin{proof}
On a fiber with its finite reduced interval decomposition, a cell
of fraction strictly between zero and one contains a reduced
endpoint in its interior. Integration proves the volume bound.
On such a cell with $k$ interior endpoints there are $k+1\le2k$
successive constant pieces. On each piece the difference of the
weights is constant of modulus at most one. Its increment costs at
most $\omega_P(\ell\delta)$. All other cells contribute zero.
Split at grid vertices and sum. This argument works for any
continuous test in place of $\varphi$, with its uniform axial
modulus and without division by $\ell$. It gives weak convergence.
Also $V_{b_j^0}=V$ and $|V_{b_j^\pm}-V|\le\delta B_G$.

Rounding reduced intervals outwards can merge components, and
rounding inwards can remove them. Neither operation increases their
number. Every surviving endpoint comes from moving an original
endpoint by at most $\delta$ on its fiber, using each at most once.
In a merged run use the two outside endpoints. This gives the
variation bound for the two sets.

Write $L_j\varphi$ for linear interpolation on the axial grid,
separately for each $w$. Then
\begin{equation}\label{outer34:hat}
 \int\varphi\,d\Lambda_{b_j^0}=\int L_j\varphi\,d\Lambda_G,\qquad
 \int f\,d\nu_{b_j^0}=\int L_j f\,d\nu .
\end{equation}
For fixed $w$ the slope of $L_j\varphi$ in $C_k$ equals
the endpoint difference of $\varphi$ divided by $\delta$.
Its integral on the occupied part is therefore $m_k(w)$ times
this difference. Summing and integrating over $w$ gives the
left side, whereas telescoping on the original intervals gives
the right side. For the second
identity use a test independent of $w$. Interpolation contracts
the supremum norm and $L_{j+1}L_j=L_j$. Thus the variations for
these two measures are nondecreasing and bounded by the respective
original variations. Here variation is the supremum of the integrals
against continuous tests of modulus at most one. This follows by
approximating both signs on disjoint compact subsets as in the
proof of Theorem~\ref{ordinary33}. Taking the supremum after
passing each test to the limit gives the reverse lower limit
inequality for all asserted variation limits.
\end{proof}

The factor $1/\ell$ matters. To obtain error at most $\epsilon$
in $J_b/V$ for all $a\le t\le1$ with $0<a<1$, it suffices to
refine until $2B_G\omega_P(hs_1\delta)\le\epsilon a h s_1 V$.
Under the radial law the omitted times have mass $a$ and under the
joint law mass $a^{d+1}$. This rule depends on the primitive and
scale. The next result concerns families chosen independently
of both.

\subsection{Uniform recovery on the approximating family}
For a family $\mathcal G$ of pairs $(S,G)$ let $\mathcal G^+$ and
$\mathcal G^0$ include every mesh of every member with weights
$b_j^+$ and $b_j^0$, respectively. Given $0<c<1$, let
$\mathcal G^-_c$ use $b_j^-$ whenever $V_{b_j^-}\ge cV$.
For slabs define $\beta_b$ as after Theorem~\ref{ordinary33},
using $\Lambda_b,\nu_b$ in place of $\Lambda_G,\nu$. Write
$A_b(z)=V_b^{-1}\int |s-z_1|\,d\beta_b(s)$.

\begin{theorem}[Transfer under outer approximation]\label{outer34:transfer}
For the $C(Y)$-valued primitives of Section~\ref{lift32:sec},
each of the following universal properties holds on $\mathcal G$
if and only if it holds on $\mathcal G^+$. The same equivalences
hold separately for $\mathcal G^-_c$ and $\mathcal G^0$.
\begin{enumerate}
\item Almost-everywhere recovery under either specified law.
\item Recovery at a prescribed point of norm approximate
differentiability under either specified law.
\item Uniform recovery over all placements at a prescribed point
of ordinary norm differentiability.
\end{enumerate}
One may include \emph{every} positive-volume inner approximation
in (1), in the radial assertion of (2), and in (3). On the line
one may do so also in the joint assertion of (2).
For scalar profiles alone all three equivalences hold
for $\mathcal G^0$, with signed projection before variation.
The set approximations can fail for scalar profiles.
\end{theorem}

\begin{proof}
\emph{Passage to the limit.}
Fix an original shape, observer and $h$. The preceding theorem
gives convergence of averages for each $z,t$ with $t>0$, even
uniformly in $z$ for fixed $t$. All sufficiently fine inner levels
meet the volume requirement. In the joint test the anchor densities
converge in $L^1$ by the volume bound. Indeed
\[
 \left\|b/V_b-\ind_G/V\right\|_1
 \le \bigl(|V_b-V|+\|b-\ind_G\|_1\bigr)/V
 \le 2\delta B_G/V .
\] Replacing them by the original
density therefore costs $o(1)$ in probability. Apply Fatou to the
strict exceptional events. For radial and uniform tests each
original anchor is approached by anchors of the successive
approximations, since every neighborhood of it has positive
original mass. Use continuity in $z$ and the same argument.
Thus each original error probability is bounded by the supremum of
the approximating probabilities at the same cutoff and tolerance.
For uniform recovery use absolute errors directly. For example, with a fixed joint tolerance and target this gives
\[
 p_G(h)\le \liminf_{j\to\infty}p_{b_j}(h)
          \le \sup_{b\ \mathrm{in\ the\ chosen\ family}}p_b(h),
\]
where $p$ denotes exceptional probability. Take the supremum
over $G$ before letting $h$ decrease. This argument uses the
common good set for the entire approximating family and needs
no uniform refinement rate in $G$.

\emph{Counting levels.}
For general profiles put $D_b=\operatorname{supp}\beta_b$.
In each of the three cases
\[
 \#D\le\liminf_{j\to\infty}\#D_b,\qquad \#D_b\le 2\#D
                       \quad\text{if }\#D<\infty .
\]
For the first inequality take any finite set of distinct points
of $D$. In disjoint axial neighborhoods choose continuous tests
with nonzero integral against $\Lambda_G$, by the sign argument
of Section~\ref{lift32:sec}. Weak convergence preserves nonzero
integrals eventually. For the second inequality the only possible
surviving levels are the adjacent grid vertices of original levels.
An endpoint already on the grid stays there if it survives. Use
the rounding argument for the sets and \eqref{outer34:hat} for
$b_j^0$. For scalar profiles and $b_j^0$ the same proof uses
$\nu$ and $\nu_b$ instead of the full measures, with $D^\nu$
in place of $D$.

The original criterion thus bounds the number of retained levels
uniformly. The sufficiency proof in Theorem~\ref{lift32:main}(1)
applies to measurable slab weights. Between successive retained
levels the weight is constant in the first variable for almost
every transverse coordinate. For scalar profiles use the transverse
integral of the weight instead. Each normalized average is a
positive weighted mean of secants. In the general case transverse
evaluation adds only the oscillation of $p(u)$ near $y$.
The same finite union of exceptional radii therefore suffices
independently of $V_b$. This proves (1).

\emph{A weighted bound at each anchor.}
For the two set approximations with general profiles, and for
$b_j^0$ with either class, we claim
\begin{equation}\label{outer34:move}
 \delta\beta_b(I)\le 2V_b,\quad
 A_b(z)\le 2+\frac{V}{V_b}A_G(z),\quad
 |A_b(z)-A_b(z')|\le 2|z_1-z_1'|/\delta .
\end{equation}
At each grid vertex the jump in modulus is at most the sum of the
neighboring weights, with exterior values zero. This proves the
first bound, also after signed projection. The last follows from
the first. To see the middle one, integrate
$(|s-z_1|-\delta)_+$ against $\beta_b$. For a rounded set use
the matching of surviving endpoints to distinct original endpoints
on each fiber. For $b_j^0$ each original mass is split between the
two neighboring vertices with nonnegative coefficients summing to
one, by \eqref{outer34:hat}. Taking absolute values can only cost
the corresponding split of the variation, also for the projected
formula. Thus this integral is at most $V A_G(z)$, and the first
bound pays for the discarded $\delta$.

For (2), Theorem~\ref{lift32:main} and \eqref{lift32:weight} give
uniformly vanishing tails of $A_G$ under the original joint laws,
or a uniform bound in the radial case. For scalar profiles use
$A_G=W_G$ with the scalar convention. These statements suffice
on the approximations once transferred to $A_b$. Indeed the norm
remainder at each retained vertex costs at most $\epsilon$ times
its displacement off the exceptional times from \eqref{rays}.
The sum is bounded by $\epsilon A_b(z)$ and the linear term is
handled by continuity as before. For radial bounds, convexity in
$z_1$ extends the original bound to all of $I^d$, so
\eqref{outer34:move} suffices.

\emph{Changing the anchor law.}
For inner sets the new probability of any anchor event is at most
$1/c$ times the old probability. Combine this with
\eqref{outer34:move}. For $b_j^0$ sample the original anchor,
then resample its first coordinate uniformly in its cell, leaving
the other coordinates fixed. Integration on each cell gives exactly
the new density $b_j^0/V$. The new value of $A_b$ is at most the
old $A_G$ plus four by \eqref{outer34:move}.

For outer sets write $H=G_j^+$ and $E=H\setminus G$. On $G$
the new density is at most the old one. Choose an original anchor
$z^*$ with $A_G(z^*)\le K$ for a common finite $K$, possible by
the uniform tail bound. On almost every fiber, each added point outside the reduced
union lies in one of the exterior strips of length $\delta$ at
its endpoints, since the same grid cell meets a reduced interval
in positive length. Consequently
\[
 (|z_1-z_1^*|-\delta)_+\ind_E(z)
 \le\sum_e |e-z_1^*|\ind_{J_e}(z_1)
\]
there, where $J_e$ extends left from a left endpoint or right from
a right endpoint by $\delta$. The sum counts the reduced endpoints
on this fiber. Integrating first in $z_1$ and then transversely
gives
\[
 \int_E |z_1-z_1^*|\,dz\le\delta V K+\delta |E|.
\]
Using \eqref{outer34:move} at $z^*$ and its Lipschitz bound gives
\[
 \frac1{|H|}\int_E A_b(z)\,dz
 \le (2+K)\frac{|E|}{|H|}+2\frac{VK+|E|}{|H|}
 \le 4+3K .
\]
Markov's inequality handles the added anchors uniformly. This
proves (2) even when the added volume is large relative to $V$.

Finally (3) follows from the equivalent variation test after
Theorem~\ref{ordinary33} and the contractions in
Theorem~\ref{outer34:approx}. The variation divided by volume is
bounded by $1/c$ times the original bound for inner sets, and by
the original bound for the other two approximations. Apply the
ordinary derivative remainder estimate directly.

\emph{Removing the inner volume restriction.}
For general profiles and any positive-volume inner approximation write
$B_b=|\Lambda_b|(I^d)$. A useful bound independent of the retained
fraction is
\begin{equation}\label{inner35:three}
                    \frac{B_b}{V_b}\le 3\,\frac{B_G}{V}.
\end{equation}
Indeed $V\le V_b+\delta B_G$ by Theorem~\ref{outer34:approx}.
Multiplication by $B_b$ and use of $B_b\le B_G$ and
$\delta B_b\le 2V_b$ give $VB_b\le3V_b B_G$.
This proves (3) for the entire inner family. For radial recovery
in (2) the original criterion gives uniformly bounded counts and
uniformly bounded $A_G$ by \eqref{lift32:weight}. Convexity as
after Theorem~\ref{ordinary33} gives a uniform bound on $B_G/V$.
Now use \eqref{inner35:three} and the count bound on all inner
approximations to apply the same remainder argument. Passage back
to the original family uses the limit argument at the start of
the proof.
\end{proof}

The constant three in \eqref{inner35:three} cannot be reduced.
On the line take $N=4k$ a power of two, $\delta=1/N$ and
$0<\epsilon<1/4$. Use the $k$ intervals
\[
 \big((4i+\epsilon)\delta,(4i+3-\epsilon)\delta\big)
                       \qquad(0\le i<k),
\]
and two further intervals of length $\epsilon\delta/2$ abutting
$0$ and $1$ inside $I$. Each long interval contains precisely
one full grid cell, and neither end interval contains one. The
ratio of the left side of \eqref{inner35:three} to $B_G/V$ is
$[k(3-2\epsilon)+\epsilon]/(k+2)$. Let $k\to\infty$ and then
$\epsilon\downarrow0$. Products with the open transverse cube
give the same ratios in every dimension.

\smallskip\noindent\emph{The line.}
With $Y$ a single point of mass one and $S=1$ the statements
apply also to the intervals of Section~\ref{halo}. Indeed
$\beta_G$ then counts the $2n(G)$ reduced endpoints, and the
original joint density of $t$ is $2t$. Theorems~\ref{ae} and
\ref{point} give the count and, for (2), a positive lower
bound on $|G|$. Hence $A_G(z)\le2n(G)/|G|$ for (2).
For (3) the scalar proof of Theorem~\ref{ordinary33} uses only
this one axis. The same arguments therefore apply verbatim.
In particular, for (2) the original criterion implies a uniform
bound on $B_G/V=2n(G)/|G|$. Hence \eqref{inner35:three} bounds
$A_b$ for every positive-volume inner set, even under its own
anchor law. The count bound and the remainder estimate give
joint as well as radial recovery. One can therefore use either
the entire inner family or the entire outer family by itself
for each of the three properties on the line.

\subsection{Two obstructions and a way to preserve cancellation}
For the joint assertion of (2) the restriction on inner volume
cannot in general be dropped in dimension two or higher. In the plane take $S=\mathrm{Id}$ and $\delta=2^{-j}$,
$j\ge4$. Put
\[
 G_\delta=((0,\delta/2)\times(0,1))\ \cup\
 \left(\big((1/2,1/2+\delta)\cup(1-\delta,1)\big)
                              \times(0,\delta^2)\right).
\]
There are six levels. On the first rectangle $A_G\le1+8\delta$,
and its complement has anchor probability at most $4\delta^2$.
These estimates give uniform tails by first removing the finitely
many coarse scales, for each of which $A_G$ is bounded. Thus
prescribed-point recovery holds under the joint law. At mesh
$\delta$ the inner approximation loses the first rectangle. The
other two rectangles have equal volumes and every anchor has
$W\gtrsim1/\delta$ by the distance to the opposite rectangle.
To apply Theorem~\ref{lift32:main} in its original normalization,
subtract $(1/2,0)$ and rescale the bounding box to $I^2$. The
new matrix is $\operatorname{diag}(1,2\delta^2)$ and the cutoff
is $h/2$ for all members. This leaves $W$ unchanged. Recovery
therefore fails for the unrestricted inner family. Taking products
with the open unit cube in the remaining coordinates preserves
all these endpoint counts, weights and anchor probabilities.
In the renormalization the extra diagonal entries may be taken to
be $\delta^2$ before rescaling and $2\delta^2$ afterwards.
The same example thus applies in every dimension $d\ge2$.

For scalar profiles there is a precise way to detect loss of
cancellation. Write
\[
 e_{j,k}^\pm=\int_Y|b_j^\pm(s,w)-m_k(w)|\,dw
                        \quad(s\in C_k),
\]
extending the sequence by zero on either side. Count the vertices
where successive entries differ, including the two exterior
vertices.

\begin{proposition}[Scalar criterion for the set approximations]\label{outer34:scalar}
For either choice of sign, almost-everywhere recovery for every
scalar primitive on all positive-volume approximations under
either law is equivalent to the two uniform bounds
\[
 \sup_G\#\operatorname{supp}|\nu|<\infty,\qquad
 \sup_{G,j}\#\{k:e_{j,k}^\pm\ne e_{j,k+1}^\pm\}<\infty .
\]
\end{proposition}
\begin{proof}
For any family of the slab sets here, a uniform bound on the
number of jumps of their scalar marginals, extended by zero, is
necessary and sufficient. Sufficiency follows by the secant proof.
For necessity one may apply the scalar construction of
Theorem~\ref{lift32:main} directly. To verify its scope, only
the signed measures of the marginals, the scales $0<s_1\le1$
and the anchor laws are used. Each measure is a finite sum of
atoms at jumps, and any required number of distinct nonzero atoms
gives disjoint bands for the construction. The grid and random
height estimates there hold for every $z\in I^d$ and
$t\ge\epsilon$. The denominator uses only $0<V_b\le1$, and the
transition and tail estimates use just the finite variation.
Thus the same proof gives joint failure, hence also failure of
the uniform radial assertion. In particular it does not require
that each slab set span the box.

Recovery on the approximations implies recovery on the original
family by the limit argument, hence the first bound. Under this
bound the cell means of the original marginal have uniformly
bounded jump counts by \eqref{outer34:hat}. The marginal of
$b_j^\pm$ is precisely that sequence of means plus or minus
$e_{j,k}^\pm$. Jumps of a sum belong to the union of the two
jump sets, and the same holds on solving for the difference.
This proves both implications, including for zero-volume inner
sets whose marginals vanish.
\end{proof}

\begin{example}[Simultaneous failure from both sides]\label{outer34:example}
In $(0,1)^2$ take $S=\mathrm{Id}$ and
\[
 G=\{0<w<1/2,\ 0<s<\sqrt{2w}\}
       \ \cup\ \{1/2<w<1,\ \sqrt{2w-1}<s<1\}.
\]
The transverse marginal at $s$ is $(1-s^2)/2+s^2/2=1/2$.
Thus $\nu=(\delta_1-\delta_0)/2$. Each scalar average is the
ordinary interval increment quotient. In a cell $(a,b)=C_k$,
the two set marginals are
\[
 q_j^+=\frac{1-a^2+b^2}{2},\qquad
 q_j^-=\frac{1-b^2+a^2}{2}.
\]
Indeed in the first half of $Y$ the outer and inner conditions are
$\sqrt{2w}>a$ and $\sqrt{2w}\ge b$, respectively, and the other
half gives the complementary inequalities at the opposite ends.
Since $b^2-a^2=(2k-1)\delta^2$, both marginals jump at every
interior vertex. In contrast the fractional weight has marginal
exactly $1/2$ at every mesh and gives the original scalar quotient
for every placement.

The two failures can be witnessed by the same primitive. For $j\ge1$,
$V_\pm=(1\pm\delta)/2$ and $q_j^++q_j^-=1$, so for a common
placement
\[
               (1+\delta)T_++(1-\delta)T_-=2T_G.
\]
Apply the scalar construction to the outer family. Given
$0<\eta<1$ we obtain one $F$, a compact set of measure
$>1-\eta/2$ with zero target and meshes tending to zero along
which the joint probability of $|T_+|>L$ tends uniformly to one
for every $L>0$ at the chosen shrinking cutoffs. The integrand
can lie in every $L^{1,q}$, $1<q<\infty$, and outside $L^1$.
For $T_G$ the probability of $|T_G|>1$ tends to zero at every
point of this set. Indeed, the two displacements have absolute
values summing to $r$, so \eqref{rays} and approximate
differentiability suffice, uniformly even in the anchor. Restrict to a compact subset of measure $>1-\eta$
where this convergence is uniform, by Egoroff and inner regularity.
The three normalized anchor densities differ in $L^1$ by
$O(\delta)$, since the sets are nested at each mesh and
$V_+-V_-=\delta$. The same probability conclusions therefore
hold under any of the three laws. On $|T_G|\le1$ and
$|T_+|>L+2$ the identity gives $|T_-|>L$. This proves
simultaneous divergence in probability on the compact set.
Since $V_-/V=1-\delta$, every fixed inner volume requirement
$c<1$ is met eventually. Taking one point of the compact set
and transporting the primitive as in the proof of
Theorem~\ref{lift32:main}(2) also gives failure at any prescribed
interior point of approximate differentiability. Joint failure
rules out uniform radial recovery as well, because each joint
exception is at most $d+1$ times the supremal radial exception.
\end{example}

The uniform test at ordinary derivatives can also fail under
either set approximation for scalar profiles, by a different
mechanism. Fix a power of two $m\ge4$ with $1-1/m\ge c$.
For each $N=2^j\ge m$ use the $N$ dyadic cells in the first
coordinate, numbered from one. Give every ordinary cell transverse
section $(0,1/2)$. In cells with index $2$ modulo $m$ use
$(0,1/2)$ on the left half and $(1/2,1)$ on the right half.
Take the union of the open rectangles with $S=\mathrm{Id}$.
The original scalar marginal is $1/2$ almost everywhere, so
$|\nu|(I)/V=2$ for every member.

At mesh $1/N$ the split cells have outer marginal one and inner
marginal zero. Their two neighbors have marginal $1/2$ for both
approximations. Thus each projected variation is at least $N/m$,
while the inner volume is $(1-1/m)V$. Both approximations span
the full axial interval. For the inner sets rescale the transverse
extent to one and use $S=\operatorname{diag}(1,1/2)$, preserving
the normalized variation. Open rectangle representatives have the
same supremal radial errors by continuity and the support convention.
Theorem~\ref{ordinary33} gives failure of (3) for each family.
The fractional rule still preserves the constant scalar marginal.

\subsection{A decreasing analytic family}
There is also an outer counterpart to the analytic exhaustion
following Corollary~\ref{lift32:balls}. In the original coordinates
of $(-1,1)^d$ put
\[
 W_j=\left\{v:\left(d^{-1}\sum_i |v_i|^{2j}\right)^{1/(2j)}<1\right\}
 \qquad (j\ge2).
\]
The power means increase to the maximum by convexity and the
bounds $d^{-1/(2j)}\|v\|_\infty\le
(d^{-1}\sum_i|v_i|^{2j})^{1/(2j)}\le\|v\|_\infty$.
Thus $W_j$ decrease to the cube modulo its boundary. Each boundary
is analytic by its nonvanishing defining gradient. For a fixed
copy inside the domain with room for the approximants, the fiber
endpoints converge almost everywhere to the cube endpoints on
its projection, and the fibers eventually disappear outside the
closed projection. Bounded convergence gives convergence of
the integrals. The inner $U_j$ and outer $W_j$ are dilates of
the same body at each $j$. After bounding-box normalization the
shapes and both placement laws agree exactly. The single scalar
counterexample constructed after Corollary~\ref{lift32:balls}
therefore works along both sequences with the same normalized
cutoffs. This explains why control of added or discarded volume
alone cannot justify interchanging refinement and differentiation.

\section{Testing one approximation at a time}\label{solo35}
Use dyadic cubes of side $\delta=2^{-j}$ in the normalized box,
in all coordinates simultaneously. On each cube $C$ put
$a_C=|C\cap G|/|C|$. Choose just one of the weights
\[
       \ind_{\{a_C=1\}},\qquad\ind_{\{a_C>0\}},\qquad a_C .
\]
These are inner exhaustion, outer approximation and fractional
approximation respectively. Use the weighted sum of box increments
divided by $r^d\det(S)\int b$ for the chosen weight $b$, omitting
zero total weight. Keep $S$ fixed. Use anchors of density
$b/\int b$ in the joint law and all anchors in its support in
the radial test. Passage to the support preserves the supremum
of strict exceptional probabilities by continuity and Fatou.

\begin{theorem}[A single rule for box unions]\label{solo35:box}
Replace each shape by all its meshes under just one of these
rules. Each universal recovery property of Theorem~\ref{box31:main}
is equivalent on the original and the new family, both for
tensors and for the class of Corollary~\ref{vector32:class}.
The same holds on the line for Theorems~\ref{ae} and~\ref{point}.
Every positive-volume inner approximation may be used.
\end{theorem}
\begin{proof}
Let $M=\sup\max_i m_i$, with $m_1=2n(G)$ on the line. Any
new jump lies at a grid vertex adjoining an old level on that
axis. Indeed adjacent cells with no such level in the interior
of their combined axial interval have equal occupancy. At the
two extreme grid vertices use the old extreme levels $0,1$
of the normalized projection. A level on the grid contributes
at most one vertex, any other at most two. When $M$ is finite the secant proof applies to the new
boxes with their normalized positive weights summing to one.

At a prescribed point suppose also that $V\ge v>0$.
Outer and fractional volumes are at least $v$. The inner loss
is at most $dM\delta$ since each partially filled cube straddles
a level. For $\delta\le v/(2dM)$ at least $v/2$ remains.
Otherwise a single retained cube gives volume at least
$(v/(2dM))^d$. The endpoint proof now applies. After redundant
cuts are removed at most $(2M+1)^d$ boxes remain, with weights
at most one. Off the common exceptional radii each product
error divided by $r^d\det S$ is $O(\epsilon)$ for fixed slopes.
For a norm primitive use the two endpoint errors divided by $rs_i$
and continuity in the transverse coordinates. Sum and use the
positive volume bound.

For the converse fix an original shape and a positive scale.
Group grid cells along each axis into single cells straddling
a level and the intervening runs, splitting runs also at levels
on the grid. For fine enough meshes each cell straddles at most
one level per axis. On each resulting product the new weight
is constant. Products involving a straddling cell have a side
of length $\delta$ and their number stays bounded for this
shape, since there are at most $2m_i+1$ groups on each axis.
Their increments tend to zero uniformly in the anchor by
uniform continuity (for a transverse side use its length in the
integral). The same holds after subdividing at the original
levels. On all other products the weights agree. Thus the
normalized averages converge for each fixed positive time. Also
$\|b-\ind_G\|_1\to0$ since the two functions agree off the
straddling cells. For all sufficiently fine meshes,
\[
 \left\|\frac b{\int b}-\frac{\ind_G}V\right\|_1
 \le \frac{2}{V}\|b-\ind_G\|_1 .
\]
Here $V=|G|$ also in dimension one. In the joint test change
back to the original density. For a radial test approximate any
original anchor by anchors of successive meshes using convergence
of the mass in every neighborhood. By continuity and Fatou on the
strict exceptional events each original error probability is
bounded by the corresponding supremum on the new family.
Only now do we take the supremum over the original shapes at
the fixed cutoff.
\end{proof}

Either sequence of sets even determines all fractions. For a fixed
dyadic $C$, the proportion of its level $n$ descendants retained
by the chosen rule tends to $a_C$ by bounded convergence. Here
one takes a limit at a fixed coarse cell before differentiation.

\subsection{A test for arbitrary rectangular partitions}
The product structure of the grid can be dropped. It matters
how many section changes the partition introduces across a
single flat cut. We give a necessary and sufficient test.

Let $\mathcal P_j$ be finite partitions of $I^d$ modulo faces
into axis-parallel boxes of positive volume, with maximum
diameter tending to zero. They need not refine one another.
Write $Q_j f$ for the average of $f$ on each cell, and
\[
 Q_j^0 G=Q_j\ind_G,\qquad
 Q_j^-G=\ind_{\{Q_j^0G=1\}},\qquad
 Q_j^+G=\ind_{\{Q_j^0G>0\}} .
\]
For a step weight $a$, let $m_i(a)$ count its nonzero jumps
in coordinate $i$, with zero exterior, on a set of positive
transverse measure. Put $m(a)=\max_i m_i(a)$, with $m(0)=0$.
For each original shape use all generations, omitting zero
weights. Keep the original matrix and use the new weight's
own normalization and anchor law as above. For $0<s<1$ take both orientations
of the cuts $H=\{v\in I^d:v_i<s\}$ and $\{v\in I^d:v_i>s\}$.
Consider the condition
\begin{equation*}\tag{C}\label{adapt36:test}
             K=\sup_{j,H} m(Q_j^0 H)<\infty .
\end{equation*}

\begin{theorem}[Coordinate cuts suffice]\label{adapt36:main}
For any one of the three rules, \eqref{adapt36:test} is equivalent
to preservation in both directions, for every normalized family
of box unions, of universal almost-everywhere recovery.
The same equivalence holds if one asks instead for preservation of
universal recovery at a prescribed point of approximate
differentiability. Either law and either input class of
Theorem~\ref{solo35:box} may be used. In the cut test one may
replace $Q_j^0$ by either $Q_j^-$ or $Q_j^+$.
\end{theorem}

\begin{proof}
\emph{Equivalence of the cut tests.}
Thresholding introduces no new levels. Conversely in a cell
$C=\prod_l(a_l,b_l)$ the fractional value of the left cut is
zero, one, or $(s-a_i)/(b_i-a_i)$. For fixed $j,i,s$ this
last number depends only on the two endpoints of the cell
interval crossing $s$. More precisely, on each line parallel
to axis $i$ off the transverse faces, the inner and outer
left cuts end at $A$ and $B$, respectively. If $A=B$ the
fractional cut is their common indicator. Otherwise its only
intermediate value is $(s-A)/(B-A)$ throughout $(A,B)$.
Each endpoint is determined by the corresponding indicator
on the line. Bounds for the two indicators therefore bound
the fractional count. Indeed on the common rectangular grid
of their jump levels the endpoint pair is constant on each
transverse cell and both endpoints are grid vertices. The
right cut follows by complementation inside the box. Inner
and outer cut indicators determine each other by complementing
the opposite orientation, at a cost of at most the two boundary
levels per coordinate. In particular if either indicator
test has uniform bound $K_0$ for both orientations, the other
has bound $K_0+2$. All fractional levels belong to the union
of these two grids and the exterior faces, so $2K_0+4$ is
a bound in \eqref{adapt36:test}. Here a line with empty inner
cut has $A=0$, and one with full outer cut has $B=1$.

\emph{From cuts to sets.}
On a partition cell the fraction of a box is the product of
its one-coordinate fractions. Each is a difference of two
left-cut fractions, allowing constant zero and one for the
extreme cuts. A shape of count at most $M$ is a disjoint union
modulo faces of at most $(M+1)^d$ boxes. Summing shows that
every approximant has at most
$2+2d(K+2)(M+1)^d$ levels per coordinate, also after thresholding.
The secant proof of Theorem~\ref{solo35:box} gives sufficiency
almost everywhere. For the point assertion the same proof
requires a volume bound. If $V\ge v>0$, the inner loss is at
most $2dM$ times the maximum cell diameter by covering the
straddled faces with coordinate strips. Fine partitions
therefore retain at least $v/2$. On the finitely many earlier
partitions use the least volume of a single partition cell.
The other two rules have mass at least $V$.

\emph{Returning to a fixed shape.}
The three approximants converge in $L^1$ by the same strip
estimate, and every fixed box union has bounded count over
its approximants. Subdivide the original and new weights at
their combined levels. The number of product cells is bounded
independently of $j$. In fact a finite step function on a
rectangular partition is constant almost everywhere on the grid
of its counted levels. To see this, first insert every coordinate
face of every cell. Across an uncounted face level each pair
of neighboring grid values agrees, since any discrepancy would
persist on an open transverse box. Erase those levels successively.
On cells having a side shorter than
$\rho$ the increments are uniformly small as $\rho\downarrow0$
at fixed positive scale, by the uniform continuity argument in
Theorem~\ref{solo35:box}. On every remaining cell the difference
of weights is bounded by $\rho^{-d}$ times the $L^1$ error.
Pass first to the limit in $j$, then let $\rho\downarrow0$.
This gives convergence uniformly in the anchor. Use the same
change of anchor density and Fatou argument as before.
In particular the passage back from approximants uses only the
count bound for the approximants of this fixed shape. The necessity proof below does
not assume such a bound when the partition test fails.

\emph{Necessity.}
If the cut test fails, for the chosen rule take a sequence
of cuts with unbounded counts. We may pass to a subsequence
with counts tending to infinity, fixed direction and orientation,
and mesh tending to zero, since each fixed partition has
finitely many levels. By reflecting the coordinates together
with their partitions we may describe left cuts. Complete each
to a normalized shape of uniformly bounded count and volume at
least $1/4$. If $s\le1/2$ adjoin the strip $3/4<v_i<1$.
For mesh less than $1/16$ the unbounded changes near the cut
are untouched. Indeed outside the mesh neighborhood of the
cut the original approximant equals the exact indicator, so
only exterior levels could be lost there. If $s>1/2$, adjoin
a small open box in $v_i>s$ inside a single partition cell
abutting $v_i=1$, with supremum one in this coordinate.
Only one cell value can change, removing at most two levels
in each direction. Thus the original shapes pass both tests,
and the approximants still have unbounded counts.

For clarity, the unbounded-count construction of
Theorem~\ref{lift32:main} applies to these step weights.
Choose an axis of unbounded count. Write $w$ for all remaining
variables. For a weight $a$ use the full face measure
\[
 d\Lambda_a(v_i,w)=\sum_e\delta_e(dv_i)
        \big(a(e-,w)-a(e+,w)\big)\,dw .
\]
Its variation projects to positive mass at every counted level.
Integrate primitive values as in \eqref{lift32:formula} with
$V=\int a$, keeping the transverse factors inside the integral.
Expanding the sum gives the weighted box formula for one signed
factor and ordinary antiderivatives of the continuous transverse
factors. Each nonzero jump
supplies a band for \eqref{lift32:cells}. The finite total
variation controls the transition and tail errors for each
chosen weight. The grid and marking estimates hold at every
anchor and use only that its law is a probability and that the
normalizing mass lies in $(0,1]$. Thus the construction gives
joint failure on a compact set of positive measure. Translating
and shrinking about a point of that set gives the point
counterexample as in Theorem~\ref{lift32:main}. Joint failure
also excludes uniform radial recovery. In dimension one the
cut test is automatic.
\end{proof}

For a fixed partition only finitely many cuts need be tested.
On a given axis sort all the cell endpoints, including zero
and one. Test each interior endpoint and one interior point
of each successive gap, in both orientations. For the inner
or outer rule all cuts in a gap have identical decisions on
every cell. For the fractional rule an equality of two cell
fractions at the chosen point might be accidental. Nevertheless
a uniform bound on the sampled fractional counts bounds both
sampled indicator counts by thresholding, hence all indicator
counts and therefore all fractional counts by the theorem.
The same statement holds on each axis separately for the choice
of sample points, with the jumps still counted on every axis.

\begin{example}[Balanced sizes do not suffice]\label{adapt36:bad}
In the unit square start with the $2^j$ by $2^j$ dyadic grid
and subdivide every other horizontal row of squares once into
four children per square. These partitions can be used in
succession as refinements. Neighboring side lengths differ by
at most a factor two. The cut $v_1<1/3$ has different fractional
values on successive rows in part of its straddled column.
Indeed the relative position of the cut in that column alternates
between $1/3$ and $2/3$. On refined rows one half of the column
has value zero or one, whereas on unrefined rows the fraction
is strictly intermediate. There are at least $2^j-1$ transverse
jumps. The inner rule changes across the rows when the relative
position is $2/3$, the outer rule when it is $1/3$.
Adjoining the strip $v_1>3/4$ gives one fixed normalized shape
witnessing failure for each rule. The issue is the arrangement
of the cells across a cut.
\end{example}

\section{Fractional weights in several signed directions}\label{mix35}
We now allow a fraction to be the original density. We distinguish
averaging on cells, moving the anchor, and adding a coordinate to
realize a density by a set. The finite sums below include products
with several signed factors depending on common transverse data.
We make no assertion about unrestricted multiple Denjoy integrals.

\subsection{The mixed increment}
Take $1\le k\le d$ signed coordinates $v\in I^k$, and write
$w\in Y=I^{d-k}$ for the others, with a singleton of mass one
if $k=d$. Keep the diagonal maps and scales of
Section~\ref{box31:sec}. Use a measurable density $0\le b\le1$
on $I^d$ with $V=\int b>0$. No spanning assumption is needed.
Assume there is a finite signed Borel measure $\Gamma$ on the
closed box satisfying
\begin{equation}\label{mix35:def}
 \int \phi\,d\Gamma=\int b\,\partial_1\cdots\partial_k\phi
\end{equation}
for polynomials $\phi$. Thus boundary terms are included.
It is unique by polynomial approximation. We can also use products
of $C^1$ functions in $v_i$ and continuous functions in $w$,
by approximating each derivative uniformly by polynomials and
integrating, and approximating the last factor uniformly.
The marginal omitting any signed variable is zero. The mixed
moment with $\phi=\prod_i v_i$ equals $V$.

Use finite sums of products of norm primitives $P_i:I\to C(Y)$
from Section~\ref{box31:sec}, one for each signed coordinate.
The integrand of a product is $\prod_i p_i(u_i)(y)$, where
$p_i$ is its norm approximate derivative and $x=(u,y)$ is the
observer. With $z=(z_1,\ldots,z_k,z')$ and transverse diagonal
block $S'$ the average is
\begin{equation}\label{mix35:av}
 \frac{1}{V\prod_{i=1}^k rs_i}
 \int\prod_{i=1}^k
 P_i(u_i+rs_i(v_i-z_i))(y+rS'(w-z'))\,d\Gamma .
\end{equation}
Use the joint anchor density $b/V$, or all anchors in its closed
support for radial or uniform tests. Use the time laws in the
ambient dimension. The averages are continuous in all placement
variables at positive scale. The target at a specified point uses
the actual derivatives there. To see that it is intrinsic, keep
the signed coordinates fixed and test on small unweighted boxes
based at the observer. For almost every transverse point the
scalar data determine the product increments, summed over the
representation, by tensor uniqueness in the signed coordinates.
Hence they determine the box averages after transverse integration.
Choose independent displacements uniform on $(-h,h)$ in the
signed slots and a transverse cube of side $h$ centered at $y$.
The finitely many norm quotients converge jointly in probability
in $C(Y)$ to their derivatives. Multiplication is continuous in
that space and averaging over the cube has norm one. The box
averages therefore converge in probability to the stated target
by continuity of the derivative functions at $y$. Uniqueness
of this limit proves independence.

\smallskip\noindent\emph{How to recognize the admissible weights.}
Let $\mathcal P$ be a finite product grid of intervals. Write
$b_{\mathcal P}$ for the cell means. This is the unique constant
on each cell preserving its mass, and averaging on a finer grid
then on a coarser grid gives the coarser means. Uniform sampling
in the cell of an anchor with law $b/V$ gives law $b_{\mathcal P}/V$.
All claims follow by integration over one cell at a time.

For $b_{\mathcal P}$ take the alternating corner measures in the
signed slots, times transverse volume on each transverse cell,
multiplied by its weight, and sum. Denote the result by
$\Gamma_{\mathcal P}$. Let $L_i$ be linear interpolation in
the $i$th signed coordinate and $E'$ transverse cell averaging.
Then for continuous tests,
\begin{equation}\label{mix35:interp}
 \int\phi\,d\Gamma_{\mathcal P}
       =\int L_1\cdots L_k E'\phi\,d\Gamma .
\end{equation}
First the transverse marginal $\mu$ of $|\Gamma|$ is absolutely
continuous. For a transverse null set $B$, approximate $\ind_B$
in $L^1(\mu+dw)$ by continuous functions of $w$. Multiply a
polynomial test in \eqref{mix35:def} by these functions. They
are allowed by uniform polynomial approximation, and no signed
derivative acts on them. Passing to the limit gives zero for
every polynomial moment of the restriction of $\Gamma$ to
$I^k\times B$, hence $\mu(B)=0$. This also treats mass on
the signed boundary faces.

For almost every $a\in I^k$ one has the measure identity
\[
          \Gamma\left(\prod_i(a_i,1]\times dw\right)
                 = b(a,w)\,dw .
\]
Indeed integrate the two sides against $\prod_i f_i(a_i)g(w)$
with continuous factors, using Fubini and \eqref{mix35:def} on
$g(w)\prod_i\int_0^{v_i} f_i(t)\,dt$. Uniqueness of measures
in $a$ and a countable uniformly dense set of $g$ give the
assertion. Write $\rho_J(s)=|J\cap(0,s)|/|J|$. On a cell
$\prod_i J_i\times B$ the cell mean times $|B|$ is thus
$\int\ind_B(w)\prod_i\rho_{J_i}(v_i)\,d\Gamma$.
Multiply by the alternating corner difference of $E'\phi$
and sum. On each axis use
\[
 \sum_{J=(a,c)}\rho_J(s)(f(c)-f(a))=Lf(s)-f(0)
\]
for linear interpolation $L$. All terms omitting a signed
variable vanish by the zero marginals. This gives
\eqref{mix35:interp}, independently of the convention on the
transverse cell boundaries.

Consequently $\|\Gamma_{\mathcal P}\|\le\|\Gamma\|$ in total
variation. As the maximum mesh tends to zero the measures
converge weakly and their variation masses converge to
$\|\Gamma\|$, by uniform approximation of continuous tests
and the continuous-test formula for variation. The norms are
nondecreasing under refinement by applying the contraction to
the finer weight. Conversely boundedness of these norms just
on the dyadic grids implies \eqref{mix35:def}. Indeed the
polynomial integrals have limits given by its right side, since
$b_{\mathcal P}\to b$ in $L^1$ by continuous approximation
and contraction. The limit functional is bounded in supremum
norm, so extension by uniform density and the Riesz representation
theorem give $\Gamma$. Thus fractions alone test admissibility.

For a fixed placement, the error in \eqref{mix35:av} on replacing
$b$ by $b_{\mathcal P}$ is at most
\[
 \frac{\|\Gamma\|\omega_\phi(\operatorname{diam}_{\max}\mathcal P)}
 {V\prod_i rs_i},
\]
where $\phi$ is its continuous integrand
against $\Gamma$, $\omega_\phi$ its modulus of continuity
and the argument the maximum cell diameter. It tends to zero
uniformly over anchors for fixed positive scale. Each grid
integral depends only on the scalar integrand up to null sets.
Indeed for almost every physical transverse point use tensor
uniqueness in the $k$ signed variables, then integrate the
continuous increments. For integrable scalar sums, even if the
individual terms are only conditionally integrable, successive
integration gives the Lebesgue value on each box. At each step
almost every remaining slice of the sum is integrable by Fubini,
so univariate uniqueness gives its ordinary integral on that
slice. Passage to the limit proves independence for
\eqref{mix35:av}, and also agreement with Lebesgue integration
for integrable data. Indeed for the pulled-back integrand $g$
on the normalized box and any $T>0$,
\[
 \left|\int g(b_{\mathcal P}-b)\right|
 \le T\|b_{\mathcal P}-b\|_1+\int_{\{|g|>T\}} |g| .
\]
First refine the grid and then let $T$ tend to infinity.

\subsection{Exact tests for the weighted family}
Let $D_i$ be the support of the projection of $|\Gamma|$
onto coordinate $i\le k$. Write $m=\max_i\#D_i$ and set
\[
 A(z)=V^{-1}\int\prod_i |v_i-z_i|\,d|\Gamma|,\qquad
 N(z)=V^{-1}\sup_{|\psi_i|\le1}
 \left|\int\prod_i (v_i-z_i)\psi_i(v_i,w)\,d\Gamma\right|,
\]
where the factors are continuous and the products run over
the signed indices. The same supremum results for bounded Borel
factors, by continuous approximation with the same bounds in
$L^1$ for the corresponding marginals of $|\Gamma|$, and
telescoping. These quantities are continuous in $z$ for a fixed
weight, by the product difference bound. For $k=1$, $N=A$.

\begin{theorem}[Several signed directions]\label{mix35:tests}
For families as in \eqref{mix35:def} the exact conditions are
as follows.
\begin{enumerate}
\item Almost-everywhere recovery of every input, for either law,
is equivalent to $\sup m<\infty$.
\item At a prescribed interior point of norm approximate
differentiability of the factors, the joint test for every input
is equivalent to $\sup m<\infty$ and
$\lim_{L\to\infty}\sup\Prb_{b/V}\{A(z)>L\}=0$.
For the radial test replace this tail condition by
$\sup_{b,S,z}A(z)<\infty$ on the anchor supports.
\item Uniform recovery over all placements at an interior point of
ordinary norm differentiability of the factors, for every such
input, is equivalent to $\sup_{b,S,z}N(z)<\infty$.
\end{enumerate}
For factors independent of the transverse variables, first
integrate $b$ in $w$ and project $\Gamma$ with its signs.
Use these data in all three tests, retaining the ambient time law.
\end{theorem}

\begin{proof}
\emph{Finite levels.}
When $m$ is finite write $\Gamma=\sum_e\delta_e\otimes\gamma_e$,
where $e$ ranges over the product of the $D_i$.
By the tail identity $b$ is a step function of $v$ with
coefficients depending on $w$. If a coordinate lies above
$\max D_i$, the tail is empty in that slot. Below $\min D_i$
the full marginal in that slot vanishes. Thus all positive cells
use endpoints in the $D_i$, even without a spanning assumption.
The measures $\gamma_e$ have
densities given by the alternating jumps of these coefficients,
including the zero exterior. This follows by integrating the step
function in \eqref{mix35:def} and using uniqueness.
In particular
\[
 N(z)\le A(z)\le m^k N(z).
\]
For the second inequality isolate a single vertex by taking nodal
indicators on its coordinates and incorporate the sign of
$\gamma_e$ in one factor. Sum the resulting bounds.

For (1), apply the norm secant argument to each of the finitely
many factors. Outside a uniform $o(1)$ fraction of radii all
levels lie on the appropriate compact sets. Each average is a
positive weighted mean of products of secants evaluated at
transverse points within $\sqrt d h$ of $y$. Continuity of the
limiting derivatives proves the assertion. For (2) subtract each
$P_i(u_i)$, permissible by the zero marginals. Off the endpoint
exception each resulting factor divided by $rs_i$ is $v_i-z_i$
times its derivative at the physical transverse point plus
an error bounded by $\epsilon|v_i-z_i|$. The derivative product
averages with weight $b/V$ by the mixed moment identity with
a transverse test. The error is at most $C\epsilon A(z)$,
with $C$ depending on the derivative norms and $k$. Discard the
joint tail first or use the radial bound.

\emph{Why all levels are detected.}
For a signed axis $i$ define a finite signed measure $\Lambda_i$
by the rule, for bounded Borel $\phi$,
\[
 \int\phi\,d\Lambda_i=
 \int\left(\int_{\prod_{j\ne i}(0,v_j)}
       \phi(v_i,a_{\widehat i},w)\,da_{\widehat i}\right)d\Gamma ,
\]
inserting $v_i$ in its original slot. Use the identity operator
for an empty set of other signed slots. The mass in variation
is at most $\|\Gamma\|$. For polynomials, \eqref{mix35:def}
applied to the inner integral gives
$\int\phi\,d\Lambda_i=\int b\,\partial_i\phi$. In addition,
\[
    \int \partial_{\widehat i}\phi\,d\Lambda_i=\int\phi\,d\Gamma
\]
by integration in all the other signed slots, since all lower
boundary terms omit at least one variable. This last identity
also holds with a continuous cutoff in $v_i$ multiplying a
polynomial, as no derivative acts on that cutoff.
On an open band in axis $i$, vanishing of $\Gamma$ implies
vanishing of $\Lambda_i$ there by definition. Conversely,
vanishing of $\Lambda_i$ there makes every polynomial moment of
$\Gamma$ multiplied by such a cutoff supported in the band zero.
Uniform polynomial approximation and exhaustion by cutoffs give
vanishing of $\Gamma$ there. Thus the projected variation of
$\Lambda_i$ has support exactly $D_i$.

If the counts are unbounded, choose an axis with unbounded
counts and apply the construction of
Theorem~\ref{lift32:main} to $\Lambda_i$. We spell out why the
change of data is legitimate. The separated bands and continuous
tests there require only a finite signed measure with those
support points. The grid estimate \eqref{lift32:cells} holds
for every anchor in the box and all $t\ge\epsilon$, using its
total variation. The marking argument integrates this pointwise
estimate against a probability of anchors. The transition and
tail errors use translation in the observer and the finite ratio
$\|\Lambda_i\|/V$, for each selected member separately.
Thus the same choices give joint failure on a compact set of
positive measure. The one-axis product used there is realized
in \eqref{mix35:av} by taking the other signed primitives to be
ordinary antiderivatives of the corresponding continuous factors
$g_j$, and multiplying the $i$th primitive by the product of
the passive factors. Indeed subtract the value at the image of
$v_j=0$ and integrate each derivative up to $v_j$, cancelling
$rs_j$. For $d=1$ the same construction uses only the first grid
and the scalar estimate, as in the scalar part of that proof.
Failure transfers to a prescribed interior point by translating
and shrinking the construction as there. Joint failure implies
failure of the supremal radial test since the time density is
bounded.

\emph{Necessity of the displacement condition.}
For finite uniformly bounded counts put $c_e=\gamma_e(Y)$ and
$W=V^{-1}\sum_e|c_e|\prod_i|e_i-z_i|$. Then
\[
 W\le A\le 2^k m^k W .
\]
For a signed cell $J$ write $q_J$ for its coefficient
integrated in $w$. The jump formula gives
$\|\gamma_e\|\le\sum_{J:\, e\in\overline J}q_J$, with at most
$2^k$ terms. For each such $J$ take $t$ in its interior.
By the tail identity $q_J=\sum_{f_i>t_i\ \forall i}c_f$.
For each $i$ with $e_i<z_i$ replace the upper sum by minus
the sum over $f_i<t_i$, using the zero marginal. Every selected
$f_i$ is now at least $e_i$ if $e_i\ge z_i$, and at most $e_i$
otherwise, since $J$ is adjacent to $e$. Consequently
$q_J\prod_i |e_i-z_i|\le VW$. Summing proves the upper bound,
and the lower one follows from $|c_e|\le\|\gamma_e\|$.

If the required bound fails, take successive members with
$W>j^{3k}$ on anchor sets of probability bounded below, using a
point mass at a chosen anchor in the radial case. Use scalar
primitives. The annular construction in the proof of
Theorem~\ref{box31:main} applies with $k$ signed slots.
In detail, discard at cost $o(1)$ anchors with
$0<|e_i-z_i|<\delta_j$ for any level, choosing $\delta_j$
separately for each finite list of levels, and discard
$t<\delta_j$. Zero displacements give zero terms.
For the remaining nonzero displacements choose the mesh smaller
than one eighth of both $\delta_j^2$ and $\delta_j$ times the
minimum positive gap, using one if no gap occurs. The transition
probability is bounded by $4(d+1)km\theta/\delta_j$, made $o(1)$.
The coefficient norm after cancellation of the scales is at
least $j^{-k}W/m^{k/2}$ by Cauchy--Schwarz, since there are
at most $m^k$ array entries and distinct levels in the same slot
use distinct plateaux. For each retained placement the probability
in the random heights of modulus at most $j$ is bounded by
$C_k(m^{k/2}j^{1-2k})^{1/(4k)}=o(1)$ by \eqref{box31:small}.
Integrating over the retained placements gives a deterministic
choice losing only $o(1)$ of their probability. The disjoint annuli and summable variation
choices there give absolutely continuous factors with ordinary
derivatives zero. The exceptional probability stays bounded below.

\emph{Ordinary derivatives.}
For sufficiency in (3) each divided difference extends
continuously across zero displacement with its derivative value.
Subtracting the constant terms and expanding about the derivatives
as in (2), each error term is now bounded by $N(z)$ times the
product of its factor norms, at least one tending uniformly to
zero. This works without a level bound.

Conversely choose members and anchors with $N(z)>4j^{2k}$.
Choose continuous tests in its definition, then interpolate on
a finite grid and insert in each slot a cutoff $\chi_i(v_i-z_i)$
vanishing near zero and outside $(-2,2)$, leaving the absolute
test value above $2j^{2k}$. This is possible by uniform approximation
and dominated convergence, since the product vanishes at any
zero displacement. Use piecewise linear cutoffs. For scale $r$
use in slot $i$ the perturbation
\[
 \frac{s-u_i}{j}\chi_i\left(\frac{s-u_i}{rs_i}\right)
 \psi_i\left(z_i+\frac{s-u_i}{rs_i},
                  z'+(rS')^{-1}(a-y)\right),
\]
clipping the arguments of $\psi_i$ to their unit boxes.
At the chosen placement this product gives modulus $>2j^k$.
As in Theorem~\ref{ordinary33} each factor has variation
$O_j(rs_i)$ in norm and quotient at most $1/j$.
Choose successively shrinking scales with disjoint annuli
in each slot and stage variation below $2^{-j}$. Earlier
terms miss the sampled points. For each stage fix a positive
supremum norm tolerance in all slots that changes its value
by less than one, possible by continuity of \eqref{mix35:av}
for its fixed positive scale. At stage $l>j$ require also that
each new factor have norm less than $2^{j-l}$ times stage $j$'s
tolerance. Only finitely many constraints occur at each step.
The sums are absolutely continuous in norm by summability of
variations of absolutely continuous terms. The quotient bound
and disjoint annuli give derivative zero at the specified
coordinates. Elsewhere the sums are locally finite and piecewise
polynomial in the signed variable with values in $C(Y)$, since
the finite interpolation grid and the clipping points in this
variable are independent of the passive arguments. Thus the norm
derivatives exist almost everywhere. The product has unbounded
averages. This proves (3).

For scalar factors integrate out $w$ at the outset. The anchor
law projects to the normalized marginal, and its support projects
onto that support by compactness. All the preceding arguments
apply, since the ambient time density is bounded and positive
on $(0,1)$.
\end{proof}

\subsection{Which partitions preserve the tests?}
Allow a collection of finite product grids containing grids of
arbitrarily small maximum mesh. In each signed coordinate require
that the longer of two adjacent cells have length at most $R$
times the shorter, with a common $R\ge1$. There is no comparison
between lengths on different axes.

\begin{theorem}[Fractional approximation alone]\label{mix35:grids}
Replacing every weight by its means on all the indicated grids
preserves each equivalence of Theorem~\ref{mix35:tests}, for
either class of factors. For almost-everywhere recovery no
adjacent-length bound is required. Already for one signed
coordinate in the plane, a collection of axial partitions
with unbounded adjacent ratios cannot preserve the joint
prescribed-point test for all families.
\end{theorem}

\begin{proof}
The limit argument of Theorem~\ref{solo35:box} works by
\eqref{mix35:interp} and $L^1$ convergence of cell means.
Conversely each original signed level contributes at most two
grid vertices to the projected support by \eqref{mix35:interp}.
Thus bounded counts transfer without conditions on lengths.

Couple $z$ and $\zeta$ by resampling in the same grid box.
We claim
\begin{equation}\label{mix35:couple}
 N_{b_{\mathcal P}}(\zeta)\le(1+2R)^k N_b(z).
\end{equation}
In one coordinate let the common cell be $J$ of length $H$.
For any continuous $f$ with $|f(s)|\le |s-\zeta_i|$ let $L$
interpolate at the grid vertices. Then
\[
       |Lf(s)-Lf(z_i)|\le(1+2R)|s-z_i|.
\]
On $J$ the absolute slope is at most one by the sum of the two
endpoint distances. On either neighbor of length $h$ it is at
most $1+2H/h$. Farther away $|s-z_i|\ge H/R$,
$|Lf(s)|\le|s-\zeta_i|$ by linearity of this distance on the
cell, and $|Lf(z_i)|\le H$. These bounds prove the assertion
also at grid vertices.

In \eqref{mix35:interp} apply this argument separately to
$f_i(s,w)=(s-\zeta_i)\psi_i(s,w)$. To handle the transverse
average of their product, sample one common transverse point
in each transverse cell and use it for all the factors on that
cell. Take the expectation after integration. For each realization
subtract the interpolated value at $z_i$ from the $i$th factor.
The integral is unchanged by the zero marginals. The resulting
factor divided by $v_i-z_i$ is Borel and bounded by $1+2R$,
using zero at equality. This proves \eqref{mix35:couple}.
It transfers boundedness and uniform tails, using the comparison
of $A$ and $N$ at bounded counts. For support suprema,
$N_{b_{\mathcal P}}$ is continuous, so almost-sure bounds under
the coupling suffice. For scalar factors projection commutes with
cell averaging in the retained axes. This proves all positive
assertions. For one signed direction with the original
axial support spanning $I$, radial recovery at an approximate
derivative and uniform recovery at an ordinary derivative transfer
even to arbitrary \emph{product} grids. Indeed the variation bound for these
tests follows by convexity at the two extreme anchors as after
Theorem~\ref{ordinary33}, and total variation contracts at fixed
volume. For radial recovery use also the level bound.

For sharpness take adjacent cells of lengths $l,H$ with
$H/l\to\infty$, reflecting the example when necessary so the
short one is on the left. Write $a$ for its left endpoint.
Take the open planar shape
\[
 G=((a,a+2l)\times(0,1))\ \cup\ ((0,1)\times(0,l^2))
\]
with identity matrix and first axis signed. Then
$V=2l(1-l^2)+l^2$, there are at most four levels and on the
large rectangle $A\le(2l+l^2)/V$. All other anchors have
probability at most $l^2/V\to0$. The original joint point test
holds, treating any finite initial segment separately.
After cell averaging the axial marginal is one on the short
cell, $l^2+(1-l^2)l/H$ on the long cell, and $l^2$ elsewhere.
It has a jump of modulus at least $1-l^2$ at $a$, including
when $a=0$. The far half of the long cell has anchor probability
at least $(1-l^2)l/(2V)$ and there the projected displacement
is at least $(1-l^2)H/(2V)$. This contradicts uniform tails,
even for scalar factors. Transverse cell averaging leaves this
calculation unchanged.
\end{proof}

\smallskip\noindent\emph{Sharpness of the factor in \eqref{mix35:couple}.}
Take one signed axis with lengths $l,H$ satisfying $l+H=1$
and $H=Rl$. For $0<\epsilon<H$ let $b$ be the indicator of
$(0,l+\epsilon)$. At $z=l+\epsilon/2$ one has $N_b(z)=1$.
The two new heights are $1,\epsilon/H$. At the far endpoint
of the second cell the new norm equals
\[
       \frac{1+(1-\epsilon/H)H}{l+\epsilon}
                           \longrightarrow 1+2R .
\]
One may approach this endpoint from within the cell on sets of
positive conditional probability. Products in $k$ signed axes
give the $k$th power, since both corner tests factor.
This proves sharpness for the pointwise comparison under
the coupling. It asserts no optimal rate for tail probabilities.

The result includes arbitrary independent dyadic generations
on the different axes. One can also leave the passive coordinates
unaveraged throughout. In that case omit $E'$ in
\eqref{mix35:interp} and the transverse resampling. Convergence
in $L^1$ follows again by continuous approximation.

\smallskip\noindent\emph{One-sided data for moving sections.}
In Section~\ref{outer34:sec} on each fixed axial cell $C$,
for almost every $w$, either sign gives
\[
 m_C(w)=\lim_{n\to\infty}\frac{1}{|C|}
                  \int_C b_n^\pm(s,w)\,ds .
\]
The limits hold simultaneously on the countably many dyadic
cells by fiberwise convergence. Their integrated $L^1$ error
over all coarse cells, weighted by cell length, is at most
$2^{-n}B_G$ for $n$ at least the coarse generation.
This follows by contraction and the volume bound of
Theorem~\ref{outer34:approx}. Thus either one-sided record
gives the full fractional test, even for scalar profiles.
Using the raw sets at all meshes instead can fail by
Example~\ref{outer34:example}. The order of the operations matters.

\smallskip\noindent\emph{A qualification for rough transverse data.}
For $k=1$ and $1\le p<\infty$, assume each weight has finitely
many signed levels. On a gap write the transverse weight as
$q(w)\in[0,1]$, up to null sets. Pair the $L^p(Y)$ increment
with this weight transported to the physical transverse box
and extended by zero. The exact almost-everywhere criterion is
bounded level counts together with ordinary Lebesgue placement
recovery on $L^p(I^d)$ for these weights, with the chosen law.
Indeed the continuous-profile obstruction above still applies,
and indefinite integration of $L^p$ inputs forces the second
condition. For sufficiency repeat the compact-set extension in
Theorem~\ref{lift32:lp}. The identity for every transverse
indicator there implies the identity for $q$ by simple approximation.
Thus on the good placements all the weighted increments equal
ordinary integrals of the same extended derivative. The pairings
are continuous in the placements by $L^1$ continuity of affine
copies of bounded weights and truncation of the fixed increment.

In particular, if $\inf V>0$ and $p>1$, all product grids with
a sequence of arbitrarily small mesh give the exact same criterion
as the original weights. This holds also at $p=1$ with a common
positive lower bound for every diagonal entry. The bounding-box
argument in Theorem~\ref{lift32:lp} applies on both families since
$0\le b_{\mathcal P}\le1$ and the mass is unchanged. Bounded counts
transfer as above. Conversely, if $D_1$ contains $n$ distinct
points, continuous tests on disjoint bands around them have
nonzero integrals against $\Gamma$. By weak convergence this
forces at least $n$ levels on all sufficiently fine grids.
Without a geometric or analytic bound for the ordinary placement
test, this reduction leaves that test to be verified.
\subsection{What an extra dimension preserves}
For a fixed $l\ge1$ add $l$ passive coordinates, keeping the
old scales and giving each added coordinate any diagonal entry
in $(0,1]$. Keep the maximum entry one. For an event independent
of the new anchors let $p$ be its original joint probability
and $\widetilde p$ its lifted probability, when the projected
anchor law is unchanged. With $a=(d+l+1)/(d+1)$,
\begin{equation}\label{mix35:time}
               p^a\le\widetilde p\le 1-(1-p)^a\le ap .
\end{equation}
Indeed $u=t^{d+1}$ is initially uniform. For an event of
conditional probability $f(u)$ the lifted integral has increasing
density $au^{a-1}$. Among $0\le f\le1$ with integral $p$ the
extremes occur on the first and last intervals of length $p$.
Subtract the corresponding indicator and use the sign on either
side of its cutoff. This proves the inequalities and their sharpness
for general events. They are uniform for bounded $a$, and events
$u>1-1/a$ show why no uniform upper transfer at zero follows
for unbounded $a$. The radial time law does not change.

\begin{theorem}[Products and subgraphs]\label{mix35:lift}
The following assertions allow full continuous dependence of
the primitives on the added passive coordinates.
\begin{enumerate}
\item Multiplying $b$ by any transverse density $c(\theta)$ in
the added variables, $0\le c\le1$, $\int c>0$, preserves all
three criteria in Theorem~\ref{mix35:tests} in both directions.
The factor may vary with the member.
\item For one additional coordinate set
$\widetilde b(v,w,\theta)=\ind_{\{0<\theta<b(v,w)\}}$.
For $k=1$ this is admissible and preserves all three criteria.
For general $k$, assuming the subgraphs admissible, it preserves
(1) and (2). In (3) descent holds, but ascent can fail for $k=2$.
\item For inputs independent of the added variables the fixed
placement averages agree for both lifts whenever defined. Thus
for these inputs all three tests transfer at every fixed
codimension.
\end{enumerate}
\end{theorem}
\begin{proof}
For products the new measure is $\Gamma\otimes c(\theta)d\theta$.
The counts and normalized $A$ are unchanged, and so is $N$ by
integrating at fixed $\theta$ for the upper bound and taking
independent tests for equality. Both lifts project the new
anchor law to the old one and the normalized mixed measure
to $\Gamma/V$, by \eqref{mix35:def}. For products the mass
and the unnormalized projection both acquire the factor $\int c$. Thus (3) of the statement follows from
\eqref{mix35:av}, \eqref{mix35:time} and projection of supports.
For an almost-everywhere assertion use Fubini, since observers
in the new interior coordinates have some positive distance to
the boundary. The same projection gives descent for (3) of
Theorem~\ref{mix35:tests}.

For one signed direction first replace $b$ by its dyadic means.
Each jump from height $b_-$ to $b_+$ becomes the difference of
the two interval indicators in $\theta$. Its integrated variation
is exactly $|b_--b_+|$. Thus the lifted measures have variation
at most $\|\Gamma\|$. The subgraphs converge in $L^1$ since
their distance equals that of the heights. The polynomial
argument after \eqref{mix35:interp} gives the lifted measure
with norm at most $\|\Gamma\|$. Its projection is $\Gamma$.
The projected variation dominates $|\Gamma|$ and the total
masses agree, so the two measures coincide after projection of
the variation. This preserves $A=N$ and all the counts.

For general $k$ projection gives one direction of the count
bound. For the other, when the original counts are bounded,
$b$ is constant in the signed cells for almost every $w$.
Its subgraph has no additional signed levels and is automatically
admissible by the finite corner formula. Integrating out all
passive coordinates gives exactly the same signed coefficients
$c_e$. Hence the comparison through $W$ in the proof of
Theorem~\ref{mix35:tests} transfers both point tests in (2).
\end{proof}

\begin{example}[New mixed jumps in a subgraph]\label{mix35:loss}
Let $d=k=2$ and $n\ge8$ be a multiple of four. Let $q$ alternate
between zero and one on the $n$ equal cells, starting with zero.
Put
\[
             b(s,t)=\tfrac12+\frac{q(s)+q(t)}n .
\]
The original mixed measure has uniformly bounded variation.
Indeed the constant gives four corner masses of modulus $1/2$,
and each remaining summand costs at most $2(n+1)/n$ by the
product formula. Since $V\ge1/2$, the original uniform test at
ordinary derivatives holds.

In the added coordinate on $1/2<\theta<1/2+1/n$ the subgraph
section has indicator $q(s)+q(t)-q(s)q(t)$. Its interior mixed
jumps are minus the products of the two alternating jumps.
Take the anchor $(0,0,1/4)$ in the support. In the supremum
defining $N$, select only the interior grid nodes in $[1/2,1)$
on each axis, use their alternating signs with one sign reversed,
and restrict one factor to the indicated $\theta$ interval.
These Borel tests are allowed. At least $(n/2)^2$ terms contribute
with the same sign, each at least $1/(4n)$ before division by
$V\le1$. Hence the lifted $N$ is at least $n/16$. The full
ordinary-derivative assertion fails, although it continues to
hold for inputs independent of $\theta$. All shapes here are
finite step weights or finite unions of boxes modulo faces.
\end{example}

\section{Choosing the lift of a fractional weight}\label{opt36}
In Example~\ref{mix35:loss} the large norm is caused by the
arrangement of the vertical intervals. Does the weight itself
force it? We answer this question for that example, then give
a finite test with a limiting criterion for every weight in
Section~\ref{mix35}.

For the example use one common interval of length $1/2$,
then two disjoint intervals of length $1/n$ outside it.
Retain the first interval everywhere, the second where $q(s)=1$,
and the third where $q(t)=1$. The projected density is exactly
$b$. On each height the signed measure is that of the square,
a union of parallel strips, or the empty set. Its integrated
variation is at most $2+4(n+1)/n$ by the same product computation
as before. Thus the normalized test is uniformly bounded for
this choice. This construction separates a failure of subgraph
lifting from a failure of every indicator lift.

\subsection{Layer formulas}
Write $v\in I^k$ for the signed coordinates. On $I^k$ alone
denote the variation in \eqref{mix35:def} for a density $f$
by $T(f)$, using $+\infty$ in the absence of a finite measure.
For finite $T(f)$ define
\[
 J_z(f)=\sup_{|\psi_i|\le1}
 \left|\int\prod_{i=1}^k(v_i-z_i)\psi_i(v_i)\,d\Gamma_f\right|
                           \qquad(z\in I^k).
\]
These quantities are unnormalized, including for the zero layer
where both are zero. Write $Z_b$ for the projection of the
closed anchor support onto $I^k$. For a density $a(v,p)$ with
passive variable $p$ in a cube put $a_p(v)=a(v,p)$.

\begin{proposition}[Integration of the layer costs]\label{opt36:slice}
The density $a$ has finite mixed measure exactly when
$\int T(a_p)\,dp<\infty$. In this case
\[
 \|\Gamma_a\|=\int T(a_p)\,dp,\qquad
             V_a N_a(z)=\int J_z(a_p)\,dp .
\]
In the second identity $V_a>0$ and only the signed coordinates
of the anchor enter. The factors may depend on all passive
coordinates.
\end{proposition}
\begin{proof}
Use Borel representatives of the densities. Modifying a
density on a null set changes almost no layer as an $L^1$ class.
Use a countable list of rational polynomials bounded by one on
$I^k$, including both signs and zero. The supremum of the absolute
integrals of their mixed derivatives against a layer is its
$T$, by rescaling, rational approximation of coefficients and
the representation argument after \eqref{mix35:interp}. For the
first $n$ tests choose a measurable maximizing signed test at
each $p$, breaking ties by index. If $\Gamma_a$ exists we may
use such tests piecewise in $p$ by continuous approximation of
the finitely many indicators for the sum of passive Lebesgue
measure and the projection of $|\Gamma_a|$. Integrating the
maximum and letting $n$ increase gives $\int T\le\|\Gamma_a\|$.
Conversely the integrated bound controls every polynomial test
on the full box in supremum norm. This gives the reverse bound
and existence by representation. For $J_z$ use tuples of
one-variable polynomials bounded by one, again with signs.
They suffice by uniform approximation. For the upper bound
apply the layer identity to each product of polynomial factors
depending on $p$, then approximate continuous factors uniformly.
For the lower bound choose one maximizing tuple from each
finite list measurably in $p$, absorbing a minus sign into the
first factor so the chosen integral is nonnegative. Such a choice
is possible because the signed polynomial evaluations are
measurable by Fubini, and ties can be resolved by index. A tuple
chosen in this way has exactly the allowed dependence on $(v_i,p)$.
For each region of constant choice the integral identity follows
by the same indicator approximation used for $T$. Summing over
the finitely many regions, using the Borel test convention preceding
Theorem~\ref{mix35:tests} and then increasing the lists proves
the lower bound by monotone convergence.
\end{proof}

In particular the subgraph is admissible exactly when
$\int_Y\int_0^1T(\ind_{\{b(\cdot,w)>\theta\}})\,d\theta\,dw$
is finite. Its exact ordinary-derivative test uses the integral
of $J_z$ on those same layers, divided by $V$, with the supremum
over $Z_b$ taken \emph{after} integration. This criterion also
covers infinite level sets.

\subsection{A finite optimization at each resolution}
An indicator lift of $b$ is a measurable set with indicator
$a(v,w,\theta)$, $\theta\in I$, satisfying
$\int_0^1 a(v,w,\theta)\,d\theta=b(v,w)$ almost everywhere.
For $T<\infty$,
$T\ge0$, define
\[
 L_b(T)=\inf_{\substack{a\ {\rm indicator\ lift}\\
                         \|\Gamma_a\|\le T}}
             \sup_{z\in Z_b} V N_a(z),
\]
with empty infimum $+\infty$. We require a finite measure
for each competitor. For such a lift, projection of the anchor law onto the old
coordinates gives precisely the law with density $b/V$, by
Fubini. Projection of its closed support is onto the old support
by compactness. In particular the set $Z_b$ in the objective
is the same for every competitor, even when the passive sections
are disconnected. Allowing several new passive coordinates gives
the same infimum, as will also follow below.

At generation $j$ partition the signed and old passive boxes
into dyadic cells $C$ and $P$ of side $\delta=2^{-j}$.
Use a single passive atom when $Y$ is a point. Let $E$ range
over all zero-one patterns on the signed cells, also denoting
their step indicators by $E$. For each $P$ take probabilities
$\lambda_{P,E}$ subject to
\begin{equation}\label{opt36:mean}
       \sum_E\lambda_{P,E}E(C)=\frac1{|C||P|}\int_{C\times P} b,
 \qquad \sum_{P,E}|P|\lambda_{P,E}T(E)\le T .
\end{equation}
Let $Z_j$ consist of the vertices of all signed cells of
positive projected mass. With the constraints above put
\begin{equation}\label{opt36:program}
 L_j(T)=\min_\lambda\ \max_{z\in Z_j}
             \sum_{P,E}|P|\lambda_{P,E}J_z(E),
\end{equation}
again taking value infinity when infeasible.
This is a finite linear program using one variable for an upper
bound on all the displayed linear forms. Indeed $T(E)$ is the sum
of the absolute corner coefficients. To compute $J_z(E)$, enumerate
values in $\{-1,1\}$ at the grid vertices of each coordinate,
since the expression
before taking absolute values is affine in every nodal test value
separately. Each $J_z$ is convex in each $z_i$ separately. Thus
the maximum also bounds the cost at all points of $Z_b$, since
every such point is in a closed occupied cell.

\begin{theorem}[Optimal indicator lift]\label{opt36:main}
For every fixed $T<\infty$, $T\ge0$,
\[
 L_j(T)\le L_b(T)+2k\,2^{-j}T,\qquad
                       \lim_{j\to\infty}L_j(T)=L_b(T).
\]
If the limit is finite the infimum is attained using one added
coordinate. The same statements hold if one initially allows
any finite number of added passive coordinates.
\end{theorem}
\begin{proof}
\emph{Sampling one coordinate at a time.}
Given an admissible lift, at fixed $(w,\theta)$ take its signed
layer $f$. In each signed axis independently sample one uniform
point in each dyadic interval. Use the same sampled point in a
given interval for all signed cells meeting that interval in the
corresponding coordinate. Evaluate $f$ at the resulting product
nodes to get an indicator pattern $E$. Use the distribution of
$E$ averaged over $\theta$ and over $w$ uniform in $P$. It has
the required means, by Fubini.

For almost every choice the corner measure of $E$ is the image
of $\Gamma_f$ under a coordinatewise rounding map. In one
coordinate with ordered samples $u_1,\ldots,u_m$, $m=2^j$, set
\[
                  \rho(s)=\delta\,\#\{l:u_l<s\}.
\]
At a grid cell with index $l$ starting at one,
$\rho(s)$ lies above its interior precisely when $s>u_l$.
Thus the upper orthant formula in the proof of
\eqref{mix35:interp} gives the sampled value simultaneously on
all cells, almost surely. The image measure has zero marginals
on dropping a signed coordinate, so these upper sums determine
all its coefficients, including those with zero coordinates,
by differences. This proves the assertion. In particular
$T(E)\le T(f)$.

Because $|\rho(s)-s|\le\delta$, pullback of each nodal test,
followed by telescoping the $k$ displacement factors, gives
\[
 J_z(E)\le J_z(f)+k\delta T(f),\qquad
 |J_z(f)-J_{z'}(f)|\le k\|z-z'\|_\infty T(f).
\]
For each $z\in Z_j$ some point of $Z_b$ is within $\delta$ in
supremum norm. Integration and Proposition~\ref{opt36:slice}
give the upper estimate, also for several added coordinates. More explicitly, for
each fixed grid vertex $z$ choose its nearby $z'\in Z_b$
\emph{before} averaging the layers. This gives
\[
 \sum_{P,E}|P|\lambda_{P,E}J_z(E)
    \le V N_a(z')+2k\delta\|\Gamma_a\|.
\]
No layer-dependent maximization over the anchor has been used.

\emph{Compactness of the layers.}
Suppose the lower limit is finite. Along a subsequence realizing
it, use minimizing probabilities, which exist by compactness
in finite dimension. Keep $w$ uniformly distributed on $Y$ and
use the corresponding law of the pattern at $w$. Encode a
pattern by its averages $q_C$ on \emph{all} dyadic signed cells
of every generation. The consistent arrays $0\le q_C\le1$,
each parent the mean of its children, form a compact metric
space $K$ by the countable product topology and diagonal
selection. Each array represents a density $f_q$ on $I^k$.
Indeed the step functions $f_{q,l}$ with these values at level
$l$ satisfy, for $h\ge l$,
\[
       \|f_{q,h}-f_{q,l}\|_2^2
          =\|f_{q,h}\|_2^2-\|f_{q,l}\|_2^2
\]
by consistency. The norms are bounded by one, giving a limit
with all the assigned means. To choose it jointly measurably,
take for each $q$ successively the least index greater than the
previous one at which the squared norm is within $2^{-4n}$ of
its supremum at step $n$. The successive differences along that
sequence are summable in $L^1$. Use the pointwise limit where
it exists and zero elsewhere. This is a Borel choice.

Pass to a weakly convergent subsequence of the joint laws on
$Y\times K$, with limit $\sigma$. For completeness, integrate
a countable uniformly dense family of continuous functions on
this compact metric space and use diagonal selection. The
limit is a positive functional of mass one, hence a probability
measure by representation. The first marginal remains $dw$.
For every fixed signed dyadic cell $C$ and continuous $g$ on $Y$,
\begin{equation}\label{opt36:bary}
 \int g(w)q_C\,d\sigma(w,q)
       =|C|^{-1}\int_{C\times Y} g(w)b(v,w)\,dv\,dw .
\end{equation}
Indeed this holds at all finer resolutions with $g$ replaced
on the right by its passive cell means, which converge uniformly.

The costs $T(f_q)$ and $J_z(f_q)$ are lower semicontinuous in
$q$ when expressed as suprema of the polynomial tests of
Proposition~\ref{opt36:slice}. For $J_z$ take mixed derivatives
of the products of $(v_i-z_i)\psi_i(v_i)$ in these tests. This
defines an extended cost even on the arrays of infinite variation.
Each integral against a continuous kernel is continuous in $q$
by uniform approximation of the kernel by dyadic steps. Apply
weak convergence to the maxima of finitely many tests, then
monotone convergence. We obtain
\[
 \int T(f_q)\,d\sigma\le T,\qquad
 \int J_z(f_q)\,d\sigma\le\liminf_j L_j(T)\quad(z\in Z_b).
\]
For the last inequality use the vertex observation after
\eqref{opt36:program}. All inequalities refer to the same
limit law.

\emph{Why the limit is still an indicator.}
For any layer of finite variation the upper orthant formula
writes it as an integral of indicators of boxes anchored at
zero against its signed measure. At mesh $2^{-l}$ the cells
straddling a face of one such box have total volume at most
$k2^{-l}$. Thus
$\|f_q-f_{q,l}\|_1\le k2^{-l}T(f_q)$.
For each prelimit indicator the quantity
\[
         \sum_{C\text{ at level }l}|C|q_C(1-q_C)
\]
is half that $L^1$ error. The sum is continuous in the array.
Its limiting expectation is therefore at most $k2^{-l}T/2$.
As $l$ increases, $L^2$ convergence and bounded convergence
give $\int\!\int f_q(1-f_q)=0$. Hence $f_q$ is an indicator
for $\sigma$-almost every pair.

\emph{Realization with one new coordinate.}
Partition $K$ successively into finite refining Borel cells of
diameters tending uniformly to zero, using finite covers by
balls. For each nonempty cell $D$ use a Borel version of the Radon--Nikodym
derivative of $\sigma(dw,D)$ relative to $dw$. Off a single
null set these nonnegative functions add from children to
parents and the root value is one. For each $w$ subdivide
$(0,1)$ in a fixed order into intervals of the child lengths
and continue within each parent. Skipping empty intervals and using a fixed convention at
endpoints, representatives of the successive selected cells
converge to a Borel map $q(w,\theta)$ by the shrinking diameters
and compactness. Null cases may be assigned a fixed array.
Its joint law with $w$ is $\sigma$, as is seen by testing
continuous functions on $Y\times K$ and using uniform continuity
on the cells. Use $\ind_{\{f_{q(w,\theta)}(v)>1/2\}}$ as the lift.
To check the projection, integrate the new indicator over
$\theta$ and subtract $b$. Its integral over a signed dyadic
cell $C$ vanishes for almost every $w$, by \eqref{opt36:bary}
tested against continuous $g$ and uniqueness of finite measures
on $Y$. Take the intersection of these full-measure sets over
the countably many $C$. For each remaining $w$ the difference
vanishes almost everywhere by uniqueness on dyadic cells. Proposition~\ref{opt36:slice} gives
both bounds for the realized lift. This proves the lower limit
inequality and attainment, and also proves divergence to infinity
if no such lift exists.
\end{proof}

\smallskip\noindent\emph{A finite check for step weights.}
If $b$ is constant almost everywhere on the dyadic product
cells of generation $j_0$, then for every $j\ge j_0$ and every
feasible budget,
\[
             0\le L_j(T)-L_b(T)\le 2k\,2^{-j}T .
\]
Indeed on each passive cell $P$ assign successive intervals of
the added coordinate to the patterns $E$, with lengths
$\lambda_{P,E}$. This realizes $b$ itself by \eqref{opt36:mean},
since the prescribed cell averages are now its actual values.
By Proposition~\ref{opt36:slice} the lift has variation at most
$T$. Its objective is at most the finite maximum by the vertex
argument following \eqref{opt36:program}. The opposite bound
comes from Theorem~\ref{opt36:main}. The same construction and
sampling show equivalence of feasibility at each such generation.
For a general weight the construction realizes only its cell means.

\begin{lemma}[Indicator layers]\label{opt36:binary}
A layer $f=\ind_D$ in the signed cube alone has finite $T(f)$
if and only if $D$ is, up to a null set, a finite union of
axis-parallel boxes. In that case $T(f)$ is the sum of absolute
values of the reduced integer corner coefficients.
\end{lemma}
\begin{proof}
The box formula gives one implication. For the converse use
the sampling in the proof of Theorem~\ref{opt36:main} on $f$.
The expected $L^1$ error is
$2\sum_C |C|q_C(1-q_C)$ where $q_C$ is the mean of $f$ on
$C$. It tends to zero by convergence of cell means. Select
patterns converging in $L^1$ with variation at most $T(f)$.
Since their corner coefficients are integers, there are at
most $\lfloor T(f)\rfloor$ nonzero corners. Thus they have
a bounded number of boxes after subdivision at those coordinates.
Pass to a subsequence with a fixed number of boxes and convergent
endpoints. The unions converge in measure to the limiting union,
discarding collapsed boxes. This proves the claim.
\end{proof}

For example, $b(s,t)=(s+t)/2$ has a finite mixed measure
by the product rule on the square, including its boundary.
Its subgraph is inadmissible. For $0<\theta<1/2$ the layers
$s+t>2\theta$ have a sloping edge and cannot agree a.e.\ with
finite unions of boxes. Indeed their vertical lengths are strictly
increasing on $(0,2\theta)$, whereas a finite union gives a step
function. Apply Lemma~\ref{opt36:binary} and
Proposition~\ref{opt36:slice}. The alternative conditions
\[
        0<\theta<s/2 \qquad\text{or}\qquad
        1/2<\theta<1/2+t/2
\]
give an admissible lift with the same projection, of variation
four. Each nonempty height layer is a rectangle. This also
minimizes variation, since projection cannot increase it and
the original measure has variation four. To check the latter,
the term $s/2$ contributes
$(\delta_1-ds)\otimes(\delta_1-\delta_0)/2$ and the other
term its transpose. Their only common atom is $(1,1)$, with
agreeing signs, and their line densities live on different edges.

\begin{corollary}[A family test]\label{opt36:family}
A family of weights admits indicator lifts with universal uniform
recovery at ordinary norm derivatives in the full lifted class
if and only if there are $C<\infty$ and finite numbers $T_b\ge0$
such that, for every member and every $j$,
\[
                  L_j(T_b)\le CV_b+2k\,2^{-j}T_b .
\]
One added coordinate suffices. The variation budgets may depend
on the members, whereas the normalized bound is common.
\end{corollary}
\begin{proof}
Use Theorems~\ref{mix35:tests} and~\ref{opt36:main}, taking
$T_b$ to be the actual lifted variation for necessity and
passing to the limit for sufficiency.
\end{proof}

In particular $\max_{1\le i\le j}(L_i(T)-2k\,2^{-i}T)$
gives increasing lower bounds converging to the optimal cost.
The finite programs have one mean constraint per grid cell
and may require exponentially many patterns. The criterion
does not provide a uniform bound for the variation budgets.
For the two approximate tests, whenever the original family
passes the test, the subgraph already suffices by bounded
counts and Theorem~\ref{mix35:lift}.

\subsection{The least possible variation}
There is a simpler monotone test for feasibility. Let $T_j^*$
be the minimum of $\sum_{P,E}|P|\lambda_{P,E}T(E)$ with only
the mean and probability constraints in \eqref{opt36:mean}.
Then
\begin{equation}\label{opt36:variation}
  T_j^*\ \uparrow\ \min_{a\ {\rm indicator\ lift}}\|\Gamma_a\|
\end{equation}
with value infinity if no admissible lift exists.
Indeed feasible laws at any level give lifts of the corresponding
cell means by intervals of the specified probabilities over each
$P$. Sampling on a coarser grid can only lower the expected
variation. Sampling any lift of $b$ gives the same upper bound
on the sequence. Conversely if $T=\sup_j T_j^*$ is finite,
the finite programs at this budget have $L_j(T)\le T$ since
$J_z(E)\le T(E)$. Theorem~\ref{opt36:main} gives a lift.
For a step weight on any finite product grid the single program
on that grid already gives the least variation. Its realizing
intervals project exactly to the original weight, and the
rounding proof works for unequal intervals by mapping each
point to the endpoint indexed by the number of samples below it.
Only the variation assertion is needed here.

\begin{example}[A strict cost of passing to sets]\label{opt36:gap}
Use the nine equal cells of a three by three square grid with
both coordinates signed. Let the arrays $B$ and $W$ be
\[
 B=\tfrac12\begin{pmatrix}1&1&1\\1&2&1\\0&1&1\end{pmatrix},
 \qquad
 W=\begin{pmatrix}2&-2&2\\0&4&-2\\-2&0&2\end{pmatrix}.
\]
The weight $B$ has variation four. Its least lifted variation
is five, even allowing arbitrary measurable layers and any
finite number of added passive coordinates.

For a row $p$ use $D(p)=|p_1|+|p_2-p_1|+|p_3-p_2|+|p_3|$.
For an array of rows $p,q,r$ the corner formula gives
$D(p)+D(p-q)+D(r-q)+D(r)$, verifying the value for $B$.
The arrays with rows $(000,110,000)$ and $(111,011,011)$
have variations four and six and average to $B$. Use each
on half of the added interval.

For the lower bound, write $a,b,c$ for the rows of $W$.
For a binary row $q$ put
$F_u(q)=\max_{p\in\{0,1\}^3}(u\cdot p-D(p)-D(p-q))$.
Substitution of the eight possible rows gives
\[
\begin{array}{c|rrrrrrrr}
 q&000&001&010&011&100&101&110&111\\ \hline
 F_a(q)&0&0&-2&-2&0&0&-2&0\\
 b\cdot q&0&-2&4&2&0&-2&4&2\\
 F_c(q)&0&0&-2&0&-2&-2&-2&-2
\end{array}
\]
Each column sum is nonpositive. Hence for every binary array
$E$ the sum of the entries of $W$ times the corresponding
entries of $E$ is at most $T(E)$. Taking the mean gives the
lower bound $\sum_{i,j}W_{ij}B_{ij}=5$ in the grid program.
By the step-weight assertion after \eqref{opt36:variation} this
also bounds every possible lift from below.
\end{example}

\section*{Acknowledgments}
The author conceived the research and devised its mathematical
framework. AI tools were used to assist with mathematical
deductions and manuscript preparation.


\begin{thebibliography}{9}
\bibitem{Guzman} M.~de Guzm\'an, \emph{Differentiation of Integrals in
$\R^n$}, Lecture Notes in Mathematics 481, Springer, 1975, Chapter VIII.
\bibitem{Saks} S.~Saks, \emph{Theory of the Integral}, second revised
edition, translated by L.~C.~Young, Monografie Matematyczne VII,
Warsaw, 1937, Chapters VII and VIII.
\bibitem{Structure} F.~Sun, \emph{Beyond the Halo Conjecture:
Structure and Extensions},
\href{https://arxiv.org/abs/2612.20778}{arXiv:2612.20778}, 2026.
\end{thebibliography}
\end{document}